\documentclass[11pt,a4paper]{article}
\usepackage[left=29mm,right=29mm,top=24mm,bottom=25mm,includeheadfoot,headheight=15pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{fancyhdr}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdfauthor={Simon Watts},
 pdftitle={A disproof of OPAC-038 by blocks of equal parts},
 pdfsubject={Lean-verified counterexamples in every sufficiently large degree},
 pdfkeywords={symmetric group, irreducible characters, partitions, Frobenius formula, Vandermonde determinant}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem*{verified}{Theorem A}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}

\newcommand{\mc}[1]{\mathcal{#1}}

\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1}\enspace}

\newcommand{\ct}{\operatorname{CT}}

\newcommand{\negli}{\mathcal{E}_{T}}
\newcommand{\abs}[1]{\left|#1\right|}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A disproof of OPAC-038\\[3pt]
by blocks of equal parts\par}
\medskip
{\large Simon Watts\par}
\smallskip
15 December 2026 \quad$\cdot$\quad Research manuscript
\end{center}
\begin{abstract}
For every sufficiently large \(n\), an irreducible character of
\(S_n\) is negative on at least \(55.9\%\) of its conjugacy classes.
This disproves Hopkins's OPAC-038. We construct rows of length
asymptotic to \((4/5)n^{1/4}\) for which the fraction of zeros tends
to zero and the fraction of negatives tends to
\(1-\exp(-16\pi/(25\sqrt6))=0.55993458\ldots\).
The same limit holds after zero entries are removed. Lean~4
verifies these statements, the comparison with sign for Miller's
statistic and a strict parity imbalance. A separate argument for a
family of rows depending on \(0<\gamma<1\) would raise the lower
bound for the lower limits of both maxima to \(1-1/e\). That improvement
depends on the full comparison in Proposition~2.
\end{abstract}

\section{A disproof in every sufficiently large degree}

For \(\lambda\vdash n\) put
\(N_-(\lambda)=\#\{\mu\vdash n:\chi^\lambda(\mu)<0\}\).
Each conjugacy class counts once. The sign representation is negative
on \((p(n)-q(n))/2\) classes, where \(p(n)\) counts partitions and
\(q(n)\) counts partitions into distinct odd parts. In fact, weighting
each part of length \(k\) by \((-1)^{k-1}\) gives
\[
 \prod_{k\ \mathrm{odd}}(1-x^k)^{-1}
 \prod_{k\ \mathrm{even}}(1+x^k)^{-1}
 =\prod_{k\ \mathrm{odd}}(1+x^k).
\]
Hopkins~\cite{hopkins} asks whether this row maximises \(N_-\) for every
sufficiently large \(n\).

\begin{verified}[Lean-verified disproof of OPAC-038]
There are partitions \(\lambda_n\vdash n\) for all sufficiently
large \(n\) such that, with \(N_0\) counting the zero entries,
\[
 \ell(\lambda_n)\sim\tfrac45 n^{1/4},\qquad
 \frac{N_0(\lambda_n)}{p(n)}\longrightarrow0,\qquad
 \frac{N_-(\lambda_n)}{p(n)}
 \longrightarrow\theta:=1-\exp\!\left(-\frac{16\pi}{25\sqrt6}\right).
\]
In particular \(N_-(\lambda_n)\ge(559/1000)p(n)>N_-((1^n))\)
eventually.
\end{verified}
\begin{proof}
Write \(\alpha=\pi/\sqrt6\). The fitted construction gives a row
ending in \(1\) with \(r=\ell(\lambda_n)-1\) and
\(r^2/\sqrt n\to16/25\). For the coefficients of \eqref{frob},
the all-degree estimate in
\texttt{AllDegrees.lean} gives \(A>0\) and
\(B/(A\sqrt n)=16/25+o(1)\) uniformly off a set of \(o(p(n))\)
columns. The construction and error estimates are detailed in the
formal proof section below.

Removing \(j\) fixed points gives
\(\Prb(f_1\ge j)=p(n-j)/p(n)\), tending to \(\exp(-\alpha x)\)
for \(j/\sqrt n\to x\ge0\). The sign in \eqref{frob} is negative
below \(16/25-\epsilon\) and positive above \(16/25+\epsilon\)
on the \(f_1/\sqrt n\) scale, outside the exceptional set.
Letting \(\epsilon\downarrow0\) proves both limits. The verified
enclosure \(0.5599345843<\theta<0.5599345845\) proves the
last assertion.
\end{proof}

\newpage
\subsection*{Two unconditional consequences of Theorem A}

Write \(s_-(n)=(p(n)-q(n))/2\) for the sign count. Let
\(N_0(\lambda)\) count the classes on which \(\chi^\lambda\)
vanishes. The two proportions of interest are
\[
 a_n(\lambda)=\frac{N_-(\lambda)}{p(n)},\qquad
 b_n(\lambda)=\frac{N_-(\lambda)}{p(n)-N_0(\lambda)}.
\]
The second denominator is positive since a character takes its
positive degree at the identity. Thus \(b_n(\lambda)\ge a_n(\lambda)\)
for every row, with equality for sign. The following deductions
use only Theorem~A and elementary counting.

\head{Miller's question about nonzero entries.}
The remark following OPAC-038 credits Alex Miller with asking which
row maximises \(b_n\) and suggests that sign may fail to do so
\cite{hopkins}. In every degree furnished by Theorem~A, its witness
\(\lambda\) satisfies
\[
 b_n(\lambda)\ \ge\ a_n(\lambda)\ \ge\ 0.559
   \ >\ \frac{s_-(n)}{p(n)}=b_n((1^n)).
\]
In particular the advantage over sign is more than \(5.9\) percentage
points even after zero entries are removed. This excludes eventual
maximality of sign for Miller's statistic. Identifying a maximising
row remains a separate question.

\head{Parity balance for nonlinear characters.}
Write \(E^-,E^0,E^+\) for the numbers of even conjugacy classes
on which the character is negative, zero or positive, respectively.
Use \(O^-,O^0,O^+\) for the corresponding odd classes. Since sign
is negative precisely on odd classes,
\[
 \begin{aligned}
 N_-(\lambda)&=E^-+O^-,\\
 s_-(n)&=O^-+O^0+O^+,\\
 N_-(\lambda)-s_-(n)&=E^--(O^++O^0).
 \end{aligned}
\]
In particular the negative odd entries cancel. For every sufficiently
large degree Theorem~A gives the quantitative violation
\[
 E^--(O^++O^0)\ \ge\ \frac{59}{1000}\,p(n)+\frac{q(n)}2>0.
\]
Every one-dimensional representation of \(S_n\) sends all
transpositions to the same sign, since they are conjugate
involutions. As transpositions generate \(S_n\), only the trivial
and sign characters can occur in dimension one. Neither beats
sign, so each witness above is nonlinear.

\head{Lower limits of the maxima.}
Writing \(m_n=\max_{\lambda\vdash n}a_n(\lambda)\) and
\(\widetilde m_n=\max_{\lambda\vdash n}b_n(\lambda)\), we obtain
\[
 \liminf_{n\to\infty}\widetilde m_n\ \ge\
 \liminf_{n\to\infty}m_n\ \ge\ \theta .
\]
Indeed \(a_n(\lambda_n)\to\theta\), and dividing by
\(1-N_0(\lambda_n)/p(n)\to1\) gives the same limit for
\(b_n(\lambda_n)\).

\newpage
\head{Dependence on the length constant.}
The formal argument fixes the limiting value of \(r^2/\sqrt n\).
Sections~\ref{row}--\ref{finish} treat a family of prescribed rows
for arbitrary \(0<\gamma<1\). The full parameter range in
Proposition~\ref{target} is the part of this argument that remains
outside the closed Lean proof. Theorem~A does not depend on it.

\begin{theorem}[All-degree asymptotic, paper argument]\label{main}

Fix \(0<\gamma<1\), put \(\alpha=\pi/\sqrt6\) and
\(s=\sqrt n/\alpha\). For the row \(\lambda_n\) of
Section~\ref{row}, with \(r\sim\sqrt{\gamma s}\) parts preceding
a final singleton, the asserted limit is
\[
         \lim_{n\to\infty}\frac{N_-(\lambda_n)}{p(n)}
                = 1-\e^{-\gamma}.
\]
\end{theorem}

The choice \(\gamma=16\alpha/25\) gives \(r\sim(4/5)n^{1/4}\)
and the limit in Theorem~A. The two constructions agree in these
asymptotic parameters. We do not identify their integer rows.
The argument fixes \(\gamma\) before taking the limit. It supplies
no numerical threshold for \(n\).

\head{Reduction to two integrals.}
Write \(f_k\) for the multiplicity of \(k\) in the column \(\mu\).
When \(f_1\ge1\), set \(b_k=f_k-\ind_{k=1}\).
Write \(\lambda=(H_0^{N_0},\ldots,H_L^{N_L},1)\) and group the first
\(r\) variables into consecutive blocks \(I_l\) of sizes \(N_l\).
Write \(l(i)\) for the block of \(i\), \(h_i=H_{l(i)}\) and
\(\mc D=\prod_l N_l!\). Define
\begin{align}
 S_k&=\sum_{i=1}^r z_i^k,\qquad Q=S_1 S_{-1},\nonumber\\
 F&=\prod_i z_i^{-h_i}\prod_{k:b_k>0}S_k^{b_k}
       \prod_{l(i)<l(j)}(1-z_j/z_i)
       \prod_{\substack{i<j\\l(i)=l(j)}}(1-z_j/z_i)(1-z_i/z_j).
       \label{density}
\end{align}
Both \(F\) and \(Q\) are unchanged by a common nonzero scaling of the
nodes. In constant-term notation put \(A=\ct F,\ B=\ct(QF)\). Then
\begin{equation}\label{frob}
                 \mc D\,\chi^\lambda(\mu)=f_1 A-B .
\end{equation}
Indeed, in the Frobenius formula~\cite[Theorem 5.15.1 and Remark 5.15.2]{frob}
divide the Vandermonde by its leading monomial. The coefficient of
the last variable \(w\) in
\(\prod_i(1-w/z_i)\prod_k(S_k+w^k)^{f_k}\)
is \((f_1-Q)\prod_k S_k^{b_k}\). The remaining forward factors within
each block may be averaged over that block since the other terms are
symmetric there. For \(m\) variables, \(V(z)=\prod_{i<j}(1-z_j/z_i)\)
satisfies \(\sum_{\pi\in S_m}V(z_\pi)=V(z)V(z^{-1})\), by expanding
the determinant in \(V(z)=\det(z_i^{m-j})/\prod_i z_i^{m-i}\).
This gives precisely \eqref{frob}, including its positive factorial.

\begin{proposition}[All-degree integral comparison, paper argument]\label{target}
Uniformly on the set of columns specified in Lemma~\ref{profiles}
there is a positive real number \(\mc M_f\) such that
\begin{equation}\label{targeteq}
 A=(1+o(1))\mc M_f,\qquad B-r^2 A=o(\sqrt n)\mc M_f .
\end{equation}
\end{proposition}

\begin{proof}[Deduction of Theorem~\ref{main} from Proposition~\ref{target}]
For a uniform partition of \(n\), removing \(j\) ones gives
\(\Prb(f_1\ge j)=p(n-j)/p(n)\).
The Hardy--Ramanujan formula~\cite{nist} gives
\(\Prb(f_1\ge\lceil xs\rceil)\to\e^{-x}\) for fixed \(x\ge0\).
In particular \(f_1=0\) has probability \(o(1)\).
Both constant terms are real. By \eqref{targeteq}, \(A>0\) and
\(B/(sA)=\gamma+o(1)\). For any fixed \(0<\epsilon<\gamma\),
\eqref{frob} is strictly negative for \(f_1/s<\gamma-\epsilon\)
and strictly positive for \(f_1/s>\gamma+\epsilon\) on the stated set.
The omitted columns have probability \(o(1)\). Letting \(\epsilon\)
decrease to zero proves the limit, with zeros counted as nonnegative.
\end{proof}

\head{Plan of the comparison.}
The central region has one free rotation. In each block we cancel
the first variation of the logarithm relative to a compact Gaussian
ensemble. Small fluctuations in the remaining phase then add in
variance. For a point outside this region, we put its exceptional
coordinates at the centre and delete only their incident factors
within their own blocks. The cost of deletion must be paid for
each label separately. The larger powers control the first block.
The smaller powers must also offset the increase in the factors
between different blocks. The same positive mass \(\mc M_f\)
will be used for both estimates.

\section{One row for each degree}\label{row}

Put \(M=\sqrt n,\ T=\log M,\ v=T^{-1/3},\ K=\lfloor M^{17/20}\rfloor\).
Take \(N=N_0\) to be the largest power of two not exceeding
\(\sqrt M/T^5\). For \(l\ge1\) put \(R_l=\sum_{g<l}N_g\).
Round \(vR_1\) to the nearest positive odd integer \(N_1\), breaking
ties downwards. Take \(N_l=\lceil vR_l\rceil\) thereafter. Stop at the first \(L\)
with \(r=\sum_{l=0}^L N_l\ge\sqrt{\gamma s}\). Set \(p_l=N_l/R_l\)
for \(l>0\). With constants allowed to depend on fixed \(\gamma\),
\begin{gather}
 p_l=(1+o(1))v,\qquad r^2/s=\gamma+o(1),\qquad
 L=O(v^{-1}\log T),\quad Lv^2=o(1),\label{counts}\\
 N_{\min}:=\min_l N_l\gg \sqrt M/T^6,\qquad
 \sum_{l>0}N_l^2=O(vM).\nonumber
\end{gather}
Indeed \(vN\to\infty\), successive totals grow by at least \(1+v/2\),
and \(r/N=O(T^5)\). The sum of squares follows by bounding
each later size by \(O(vr)\).

Let \(d_0=0\) and set, for \(1\le l\le L\),
\begin{equation}\label{height}
 d_l=M^{-2/3+l/(3(L+1))},\qquad
 H_l=\operatorname{round}\left(\frac{s\log(1+p_l)/N_l-R_l}{d_l}\right)
\end{equation}
initially, resolving ties upwards. Add the unique integer in
\([0,N)\) to \(H_1\) that makes
\(H_0=(n-1-\sum_{l>0}N_l H_l)/N\) integral. This works because
\(\gcd(N_1,N)=1\). We use these heights in \(\lambda_n\).

Write \(\negli\) for a bound \(O_{A,R,\gamma}(T^{-A})\) for every
fixed \(A>0\), possibly different at each occurrence. Here \(R\) is
a fixed large box radius chosen below. We call such errors negligible and may multiply them
by any fixed power of \(T\). All constants implicit in \(O_R\)
and \(o_R\) also allow dependence on \(\gamma\). Since \(T/(L+1)\gg T^{2/3}/\log T\),
\(d_g/d_l=\negli\) for \(g<l\).
Now \(s\log(1+p_l)/p_l-R_l^2\asymp M\) by \(\gamma<1\).
Rounding and adjustment change \(d_l R_l H_l\) by \(O(M^{2/3})\).
Thus \(H_l\asymp M/(R_l d_l)\) for \(l>0\),
\(\sum_{l>0}N_l H_l\ll M^{5/3}\) by depth separation, and
\(H_0\sim M^2/N\). These bounds give \(H_0>\cdots>H_L>1\).
The row depends only on \(n,\gamma\).

\section{Uniform estimates for a typical column}

Angles are in radians. Write \(D(u)=|1-\e^{\ii u}|\) and
\(U_a(u)=\min(1,D(u)^2/a^2)\), \(V_a(u)=\log(1+D(u)^2/a^2)\).
All errors below are uniform on the indicated sets.

\begin{lemma}\label{profiles}
A set of \((1-o(1))p(n)\) columns satisfies \(f_1\ge1\),
\(b_k=0\) for \(k>CMT\), \(kb_k\le CMT\), and
\begin{align}
 \abs{\sum_{k\le j}(kb_k-s)}
 &\ll MT\sqrt j+j^2+1\qquad (1\le j\le K),\label{prefix}\\
 \sum_{k>K} k^2 b_k&\asymp M^3,\qquad \sum_{k>K} k^4 b_k\ll M^5,
 \label{moments}\\
 \sum_{k>K} b_k(1-\cos ku)&\gg M U_{1/M}(u).\label{highfloor}
\end{align}
For \(M^{-2/3}/2\le t\le 2M^{-1/3}\) and all \(u\),
\begin{align}
 \sum_{k\le K} b_k\e^{-kt}(1-\cos ku)
 &\ge (1-o(1))\,\frac s2
          \log\left(1+\frac{D(u)^2}{4\sinh^2(t/2)}\right).\label{logfloor}
\end{align}
For each \(a=d_l,\ l>0\), and \(a/2\le t\le2a\) the portion on
\(1/a\le k\le2/a\) is at least \(c M U_a(u)\).
\end{lemma}

\begin{proof}
Use independent geometric variables \(f_k\) with
\(\Prb(f_k\ge m)=\e^{-km/s}\) for integer \(m\ge0\), as in
the conditioning method of Fristedt~\cite{fristedt}. Given
\(\sum k f_k=n\) the law is uniform. The conditioning probability is
\[
 p(n)\e^{-n/s}\prod_{k\ge1}(1-\e^{-k/s})\gg M^{-2}.
\]
Indeed the negative log of the product is
\(\sum_{j\ge1}1/[j(\e^{j/s}-1)]\le\alpha^2 s\), and
\(p(n)\sim\e^{2\alpha M}/(4\sqrt3\,n)\) by~\cite{nist}.
We prove all bounds with failure probability \(o(M^{-2})\)
before conditioning, except for \(f_1\ge1\) which follows after
conditioning by the deletion identity in Section~1.

Let \(Y_k=k f_k/s\). Then \(\Prb(Y_k>x)\le\e^{-x}\)
for \(x\ge0\), and \(\E Y_k=(k/s)/(\e^{k/s}-1)\).
For real finitely supported weights \(c_k\), expansion of the
exponential using \(\E Y_k^m\le m!\) gives
\(\E\e^{z(Y_k-\E Y_k)}\le\e^{Cz^2}\) for real \(|z|\le1/4\).
Multiplication and the exponential Markov inequality, taking the
parameter to be a small constant times
\(\min(x/\sum c_k^2,1/\max|c_k|)\), give
\begin{equation}\label{bern}
 \Prb\left(\abs{\sum c_k(Y_k-\E Y_k)}>x\right)
 \le 2\exp\left[-c\min\left(\frac{x^2}{\sum c_k^2},
                                    \frac{x}{\max|c_k|}\right)\right].
\end{equation}
We omit identically zero weights. A union bound first gives support
up to \(J=\lceil CMT\rceil\), using \(\sum_{k>J}\e^{-k/s}\),
and \(\max_{k\le J}Y_k\le CT\), for \(C\) large. For prefix sums
take \(x=C'T\sqrt j\) in \eqref{bern} with unit weights and \(C'\)
large. The mean error after multiplying by \(s\) is \(O(j^2)\)
since \(\E Y_k=1+O(k/s)\) there. Removing a singleton costs one.
For \(m=2,4\), take \(c_k=k^{m-1}\) through \(J\) and \(x=M^m\).
The exponent is \(\gg M/T^{2m-1}\), and the mean sum is \(O(M^m)\)
by exponential decay beyond \(k=s\). Multiplying by \(s\) gives
the upper bounds in \eqref{moments}.

\head{Uniformity at small angles.}
Use \(0\le u\le\pi\) by periodicity and symmetry. For
\(q>0\) set \(W_q(u)=\min(1,u^2/q^2)\).
For the sum in \eqref{logfloor} keep only
\(T^4\le k\le K\) and apply \eqref{bern} to
\[
 c_k=\frac{\e^{-kt}(1-\cos ku)}{k W_t(u)}
\]
with the continuous value at zero. These are \(O(1/k)\), since for
\(u\le t\) the numerator is bounded by \(\e^{-kt}k^2u^2/2\).
Both \(\sum c_k^2\) and \(\max |c_k|\) are \(O(T^{-4})\).
The deviation at \(x=T^{-1/2}\) has probability at most
\(2\e^{-cT^3}\). For the indicated band take \(q=a\) in the
denominator and keep only indices in the band. For the high band
\(s\le k\le2s\) take \(q=1/s\) and omit \(\e^{-kt}\). The same
bounds hold since \(kq\le2\) on either band.

These estimates hold simultaneously up to an additional \(o(T^{-1/2})\)
error. In fact, take meshes of spacing at most \(M^{-12}\) in \(u,t\)
including endpoints, and use the finitely many band choices.
On \(u\le q\) write the quotient
\((1-\cos ku)/W_q(u)=(kq)^2\int_0^1(1-z)\cos(kuz)\dd z\).
On \(u\ge q\) use \(1-\cos ku\). The pieces agree and their first
derivatives, including the exponential and \(1/k\), are \(O(M^4)\)
since \(k=O(M)\), \(q\le1\), and \(q\) is fixed or \(t\).
The bound on \(\max Y_k\) makes the interpolation error negligible.
The union bound over the polynomial size mesh preserves the required
failure probability.

\head{Deterministic sums.}
For \(m\to\infty\), real or integral,
\begin{equation}\label{bands}
 \sum_{m\le k\le2m}(1-\cos ku)\gg m\min(1,m^2 u^2).
\end{equation}
For \(mu\le1\) use the quadratic lower bound on \([0,2]\).
For \(1\le mu\le10\) the normalised sum converges uniformly to
\(\int_1^2(1-\cos(y\,mu))\dd y\) in the sense of a Riemann sum,
whose integral has positive minimum in this range.
For \(mu>10\) the geometric sum of exponentials has modulus at most
\(\pi/u\). The band means \(\E Y_k\) are bounded below there,
and \(\e^{-kt}\ge\e^{-4}\) on the low band. The uniform deviations
just proved yield both band bounds. Sending \(u\to0\) in
\eqref{highfloor} gives the remaining second moment lower bound.

For the full low sum the means are \(1+O(K/s)\).
The identity
\[
 \sum_{k\ge1}\e^{-kt}(1-\cos ku)/k
   =\tfrac12\log(1+D(u)^2/(4\sinh^2(t/2)))
\]
follows by expanding the logarithm. The right side is \(\gg W_t(u)\).
The tail above \(K\) is \(o(W_t(u))\), using \(Kt\gg M^{17/20-2/3}\)
and the same quotient estimate. For \(u\le M^{-1/6}\) the discarded
initial sum is \(O(T^8 u^2)=o(W_t(u))\). For larger \(u\) it is
\(O(\log T)\) against a right side \(\gg T\).
All retained terms have \(k>1\). Multiplication by \(s\) now proves
\eqref{logfloor} for the \(b_k\).
\end{proof}

Fix one such column for the rest of the proof. Put
\(D_k=\sum_l N_l\e^{-kd_l}\). We record two consequences. First,
\(\sum b_k\ll MT^2,\ \sum_{k\le K} kb_k\ll MK\), and
\(\sum_{k>K}k^3 b_k\ll M^4\) by Cauchy--Schwarz. For \(l>0\),
\(a=d_l,\ j=1,2,\ h=0,1,2\), and any fixed \(\xi>0\),
\begin{equation}\label{decay}
 \sum_{k\le K}\frac{k^j b_k\e^{-\xi ka}}{D_k^h}
       \ll_{\xi} \frac{M}{R_l^h a^j}.
\end{equation}
Here \(D_k\ge R_l\e^{-kd_{l-1}}\) absorbs at most half the decay
for large \(M\). Partial summation of \eqref{prefix} gives the bound
for \(j=1\), since \(T\sqrt a=o(1)\) and \(Ma\to\infty\).
For \(j=2\) absorb another factor \(ka\) into the exponential.

\begin{lemma}[One pair in different blocks]\label{angular}
Suppose \(a=d_l,\ l>0\), \(t,h=(1+o(1))a\) and positive numbers
\(C_k\le(1+o(1))r\) satisfy \(C_k\le2R_l\) on
\(1/a\le k\le2/a\). Uniformly in \(u\), for some \(c>0\)
depending only on \(\gamma\),
\begin{align}
 \sum_{k\le K}\frac{b_k\e^{-kt}(1-\cos ku)}{C_k^2}
 &\ge \tfrac12\log\left(1+\frac{D(u)^2}{4\sinh^2(h/2)}\right)
       +c\left(V_a(u)+\frac M{R_l^2}U_a(u)\right).\label{pair}
\end{align}
\end{lemma}
\begin{proof}
Choose fixed \(\gamma<\zeta<1\). Use fraction \(\zeta\) of the
left side in \eqref{logfloor} with the global bound on \(C_k\).
The coefficient of \(V_a/2\) obtained is \(\zeta/\gamma+o(1)>1\).
Indeed for \(z\ge0\) and \(b>0\), \(\log(1+bz)\) lies between
\(\min(1,b)\) and \(\max(1,b)\) times \(\log(1+z)\), by concavity.
This also compares the first term on the right to \(V_a/2\).
Use the remaining fraction on the stated band with \(C_k\le2R_l\).
\end{proof}

\section{The compact reference integrals}\label{ensemble}

In this section \(N\) denotes the full size of any one block and
\(s\) in a trace subscript denotes a real trace value.
Fix \(1\le p\le N\). On \([-3R,3R]^p\) let
\[
 w_p(x)=e^{-N\sum x_i^2/2}\prod_{i<j}(x_i-x_j)^2,\qquad
 Z_p=\int w_p(x)\,dx,\qquad dP_p=w_p\,dx/Z_p .
\]
Use \(Z_0=1\). These constants depend on \(R,N\) throughout the
section. Write \(h(x)=\max(-R,\min(R,x))\). Take as \(\nu\) the
mean empirical distribution of \(h(x_i)\) at \(p=N\). It is a
symmetric probability on \([-R,R]\). This same choice works in the
top block, including the trace constraint.

\head{Concentration on a box.}
We include the argument for the variance bound to make its uniformity
under a change of weight explicit. See also Breuer and
Duits~\cite[Proposition 4.4]{bd}.

For real Lipschitz \(F\) put \(S_F=\sum_i F(x_i)\) and
\(L_F=\operatorname{Lip}(F)\). For any \(t\in\mathbb R\),
\[
 \mathbb E_p e^{t(S_F-\mathbb E_p S_F)}
 \le e^{9R^2 L_F^2 t^2/2}.
\]
To prove this, tilt by \(e^{tS_F}\) and form the orthonormal
polynomials \(P_0,P_1,\ldots\) for the one-variable measure
\(d\lambda=e^{-Nx^2/2+tF(x)}dx\) on the box. Gram–Schmidt applies
since any nonzero polynomial has positive squared integral. Let
\[
 K_p(x,y)=\sum_{j=0}^{p-1}P_j(x)P_j(y).
\]
The tilted joint law equals \(\det(P_{i-1}(x_j))^2\prod_j d\lambda(x_j)/p!\).
The leading coefficients give the Vandermonde up to a constant.
Integrating the two determinant expansions forces equality of the
permutations and gives the factor \(p!\). Leaving one or two
coordinates unintegrated gives the counting densities
\(K_p(x,x)\) and \(K_p(x,x)K_p(y,y)-K_p(x,y)^2\) for single labels
and ordered distinct pairs. For two labels the surviving permutations
either agree or interchange those two labels, with opposite signs.
It follows by \(\int K_p(x,y)^2\,d\lambda(y)=K_p(x,x)\) that
\[
 \operatorname{Var}_t S_F
 =\tfrac12\iint(F(x)-F(y))^2K_p(x,y)^2\,d\lambda(x)d\lambda(y)
 \le L_F^2\operatorname{Var}_t S_{\mathrm{id}} .
\]
The last variance equals
\[
  \sum_{j<p}\left(\|xP_j\|_2^2-
         \sum_{k<p}|\langle xP_j,P_k\rangle|^2\right)
  =|\langle xP_{p-1},P_p\rangle|^2\le 9R^2.
\]
The equality uses only the degrees of the polynomials. The log moment generating function
has second derivative equal to this tilted variance, with the
appropriate Lipschitz factor for \(F\). Integrating twice proves the
claim for both signs of \(t\).

Apply it to \(F_j=(h/R)^j\), of Lipschitz constant at most \(j/R\).
For \(X_j=S_{F_j}-\mathbb E_p S_{F_j}\),
\[
 P_p(|X_j|\ge u)\le 2e^{-u^2/(18j^2)},\qquad
 \mathbb E_p e^{X_j^2/(36j^2)}\le3.
\]
The second bound follows by integrating the first. Define
\(\widehat Y_p=\sum_{j\ge1}2^{-j}|X_j|\). The weights
\(j2^{-j}/2\) sum to one, so convexity gives
\[
 \mathbb E_p e^{\widehat Y_p^2/144}\le3.
\]
For the comparison of lists with different lengths, define
\[
 Y(z_1,\ldots,z_N)=\sum_{j\ge1}
    \frac{|\sum_{i=1}^N z_i^j-N\int t^j\,d\nu(t)|}{(2R)^j}
 \qquad (|z_i|\le R).
\]
Let \(Y^{\rm clip}(x)\) be \(Y\) evaluated on the list \(h(x_1),\ldots,h(x_p),0^m\), with
\(m=N-p\) and the original full centre \(\nu\). At zero tilt
the first \(p\) polynomials
are the same ones used for \(N\). The expectation difference for
\(S_{F_j}\) is at most \(m\), by summing the missing diagonal terms
and \(|F_j|\le1\). Hence \(Y^{\rm clip}\le\widehat Y_p+m\).
On the smaller box \([-R,R]^p\) this is the desired statistic
on the unmodified coordinates padded by zeros. Clipping matters,
since a raw coordinate larger than \(2R\) in absolute value can
make the infinite moment sum diverge.

\head{Deletion and large coordinates.}

For every real \(x\),
\[
 \tfrac12\int_{-1}^1 \log|t-x|\,dt\ge -1.
\]
In fact the integral of the negative part over any interval is bounded
by \(\int_{-1}^1-\log|u|\,du=2\). Integrating a new coordinate
over \([-1,1]\) and applying Jensen shows
\[
  Z_p\ge 2e^{-N/2-2(p-1)}Z_{p-1},\qquad
  Z_{N-m}/Z_N\le e^{3Nm}.
\]
Conversely, if one coordinate has \(|x_i|\ge R/64\), drop it
using each distance bound \(6R\). A union bound gives
\[
 P_p\!\left(\max_i|x_i|\ge R/64\right)
 \le p(6R)^{2p-1} e^{-NR^2/8192+3N}.
\]
This is \(O(e^{-cN})\) for sufficiently large fixed \(R\). The
coefficient \(3\) in the deletion cost is independent of \(R\).

\head{The trace constraint.}

For a constrained top list of \(p>0\) points let
\(\Sigma_s=\{x\in[-R,R]^p:\sum_i x_i=s\}\), with measure
\(d\lambda_s=dx_1\cdots dx_{p-1}\) after eliminating the last point.
For \(g\in[-1,1]\) put \(y_i=x_i+(g-s)/p\). Then \(y\) belongs to the
larger box, the determinant in the variables \(x_1,\ldots,x_{p-1},g\)
has absolute value one, and
\[
 w_p(y)=w_p(x)\exp\big(N(s^2-g^2)/(2p)\big).
\]
The determinant follows by adding the first \(p-1\) rows to the
last. For a nonempty slice and \(p\ge0.9N\), this gives
\[
 Y(x)\le \widehat Y_p(y)+m+2(|s|+1)/R .
\]
Here \(\sum j2^{-j}=2\), and the inserted zeros do not change.
If \(|s|\le Rm\), \(0\le a\le1/288\), the previous bounds yield
\[
 e^{s^2/2}\int_{\Sigma_s} e^{aY(x)^2} w_p(x)\,d\lambda_s
 \le \frac{3e^{5/9}}{2}
       \exp(2a(3m+2/R)^2)\, Z_p .
\]
Indeed average over \([-1,1]\), use \(N/(2p)\le5/9\) and
\(1-N/p\le0\) in the trace exponent, then enlarge the translated
set to the whole box. Without a trace constraint one has
\[
 \int_{[-R,R]^p} e^{aY(x)^2}w_p(x)\,dx
 \le\int_{[-3R,3R]^p}e^{a(Y^{\rm clip}(x))^2}w_p(x)\,dx
 \le 3e^{2am^2} Z_p .
\]
This also covers \(p=0\) by convention.

For \(p=N\) the trace-zero box mass restricted further to
\(\max|x_i|\le R/32\) is at least
\[
  \frac{1-O(e^{-cN})}{\sqrt{2\pi}} Z_N .
\]
For this lower bound start with \(y\) in the box of radius \(R/64\).
Put \(g=\sum_i y_i\), \(x_i=y_i-g/N\), and use the same determinant.
Then \(\max|x_i|\le R/32\) and the integral of
\(e^{-g^2/2}\) on the whole real line is \(\sqrt{2\pi}\). Thus the
trace-zero law restricted to a central top region has an exponential
square moment for \(Y\) bounded by an absolute constant. We use this for any measurable region between the trace-zero
box of radius \(R/32\) and \(\Sigma_0\).

\section{The local logarithm}\label{local}

Return to \(N=N_0\). Define \(\rho=N/\sqrt M\asymp T^{-5}\) and
\begin{align}
 \tau=\tau_0&=N\left(\sum_{k>K}k^2 b_k\right)^{-1/2}\asymp\rho/M,
       \nonumber\\
 B_l(t)&=\frac{p_l\e^{-t}}{1+p_l\e^{-t}},\qquad
 J_l=\int_0^\infty t B_l(t)\dd t,\qquad
 \sigma_l^2=\frac{N_l^2}{sJ_l-R_lN_l},\qquad
 \tau_l=d_l\sigma_l\quad(l>0).\label{width}
\end{align}
Both \(J_l\) and \(\int_0^\infty B_l(t)\dd t=\log(1+p_l)\)
lie between \(p_l/(1+p_l)\) and \(p_l\).
Hence \(sJ_l-R_lN_l\asymp Mp_l\), so
\[
 \sigma_l^2\asymp R_lN_l/M,\quad
 \max_{l>0}\sigma_l\ll\sqrt v,\quad
 \min_{l>0}\sigma_l\gg T^{-6},\quad
 \tau_g/\tau_l=\negli\quad(g<l).
\]
The widths may depend on the column. All the heights remain fixed.

For probability measures \(\eta_l\) on a fixed complex disk of
radius \(B\), write \(\eta_l(h)=\int h\,d\eta_l\). Put
\[
 \begin{split}
 \mathcal F(\eta)={}&
 \sum_k b_k\log\left(1+\sum_l
    \frac{N_l e^{-kd_l}}{D_k}\,\eta_l(e^{ik\tau_l y}-1)\right)
 -i\sum_l N_lH_l\tau_l\eta_l(y)\\
 &+\sum_{g<l}N_gN_l\iint
   \log\frac{1-e^{-(d_l-d_g)+i(\tau_l y-\tau_g x)}}
             {1-e^{-(d_l-d_g)}}\,d\eta_g(x)d\eta_l(y)\\
 &+\sum_l N_l^2\iint
   \log\frac{\sin(\tau_l(x-y)/2)}{\tau_l(x-y)/2}
                       \,d\eta_l(x)d\eta_l(y).
 \end{split}
\]
Use the value 1 for the sine quotient at zero and the analytic
logarithm near 1. The estimates below put each argument in this
neighbourhood, for every choice of probability measures on a spatial
disk of radius \(B\) once \(M\) is large. Differentiate with respect
to probability measures along zero-mass directions \(\delta_z-\delta_0\).
For this differentiation extend the formula locally to finite signed
measures of mass one on the disk. For each fixed \(n\) the power sums
with \(b_k>0\) form a finite list and their normalised values stay
in a disk strictly inside the domain of the logarithm. Continuity in
total variation thus gives an open neighbourhood of every probability
on which the directional derivatives are defined. The uniform bounds
will be evaluated at probabilities only.
Divide the first derivative in block \(l\) by \(N_l^2\) and the second
in blocks \(l,j\) by \(N_lN_j\). Kernel size means the supremum on the
disk, or bidisk, in those directions. One can enlarge \(B\) by a
fixed factor before estimating to obtain spatial derivative bounds
on the smaller disk by Cauchy's inequality.

\begin{lemma}[Local expansion]\label{localest}
Up to a remainder with both normalised kernels bounded by \(\negli\),
\(\mc F=\sum_l N_l^2 F_l(\eta_l)\), where
\begin{align}
 F_0(\eta)&=-\tfrac12\eta(y^2)+\tfrac12\eta(y)^2+E_0(\eta),\nonumber\\
 F_l(\eta)&=-\tfrac12\eta(y^2)+a_l\eta(y^3)+E_l(\eta)\quad(l>0).
 \label{Fexp}
\end{align}
The two kernels of \(E_0\) are \(O_B(\rho)\). For \(l>0\),
\(a_l\in\ii\R,\ |a_l|\ll_B\sigma_l\), and both kernels of \(E_l\)
are \(O_B(v)\). Its first kernel at a symmetric probability on the
real interval is \(O_B(\sigma_l^2+v\sigma_l)\).
\end{lemma}

\begin{proof}
In power-sum logarithms only \(k\) with \(b_k>0\) are included.
For \(k>K\) all later blocks together cost \(O_B((r/N)\e^{-kd_1/2})\)
in the normalised power sum, also on differentiating up to twice.
The top term satisfies \(\max_{b_k>0} k\tau\ll T\rho=o(1)\).
Expansion of \(\log\eta_0(\e^{\ii k\tau y})\) gives
\[
 \ii k\tau\eta_0(y)-\tfrac12(k\tau)^2
       \big(\eta_0(y^2)-\eta_0(y)^2\big)+O_B((k\tau)^3).
\]
The same error holds for both kernels by the convergent series.
Sum with \(b_k\) and divide by \(N^2\). The second moment sets the
quadratic coefficient, the cubic error is \(O_B(\rho)\), and after
the top height the linear coefficient is bounded by
\[
 \tau\left(\sum_{k\le K} k b_k+\sum_{l>0} N_l H_l\right)/N^2
 \ll \tau(MK+M^{5/3})/N^2=\negli
\]
by \(\sum k b_k=\sum_l N_lH_l=n-1\). On \(k\le K\) the top
displacement is negligible since \(K\tau=\negli\).

\head{Separating the remaining blocks.}
Write \(t_l=kd_l,\ w_l=N_l\e^{-t_l}/D_k\), and
\(\delta=\max_{l>0}d_{l-1}/d_l=\negli\).
Using the earlier terms in \(D_k\) gives
\begin{align*}
 w_l&\le p_l\e^{-(1-\delta)t_l},\\
 |w_l-B_l(t_l)|
 &\le w_l\left(kd_{l-1}+\sum_{j>l}(N_j/R_l)\e^{-t_j}\right).
\end{align*}
The second inequality follows by comparison with the denominator
\(R_l+N_l\e^{-t_l}\). Multiply by
\(|\e^{\ii\sigma_l t_l y}-1|\le B\sigma_l t_l\e^{B\sigma_l t_l}\).
The result is \(\negli\) uniformly, using \(kd_{l-1}\le\delta t_l\)
and \(t_l\le\delta t_j\) for \(j>l\).
Each weighted displacement and its first direction are
\(O_B(p_l\sigma_l t_l\e^{-t_l/2})\). Their absolute sum is
\(O_B(Lv^{3/2})=o(1)\). Products from two distinct blocks are
\(\negli\), by the same separation. Expanding the logarithm around
one therefore replaces the low part by a sum over \(l>0\) of
\[
 \sum_{k\le K}b_k\,g_l(kd_l),\qquad
 g_l(t)=\log\big(1+B_l(t)\eta_l(\e^{\ii\sigma_l t y}-1)\big).
\]
Indeed mixed terms contain two distinct weighted displacements even
when differentiated, with a differentiated factor bounded in the same
way. Equivalently, for two derivatives use the products of the first
directions divided by the squared trace. All normalised errors remain
\(\negli\) since \(\sum b_k/N_{\min}^2\) grows only as a power of \(T\).
These bounds verify the asserted logarithm branches.

For \(a=d_l\), put \(h(t)=g_l(t)/t\), continued to zero.
Then \(|h(t)|+|h'(t)|\ll_B\e^{-t/4}\), also for the first two kernels,
by the series at zero and exponential decay for \(t\ge1\).
In \(a\sum_{k\le K} k b_k h(ka)\) replace \(k b_k\) by \(s\).
Abel summation against \eqref{prefix} costs
\(O_B(MT\sqrt a+1/a+a)\), by integrating the bound for \(h'\)
and including the exponentially small endpoint. Passing to the integral
costs \(O_B(sa+s\e^{-Ka/4})\). All these errors divided by \(N_l^2\)
are \(\negli\). The cross logarithm for \(g<l\) is
\(\log(1-\ii\sigma_l y)+\negli\) by Taylor expansion in \(d_l\)
and separation. The within-block sine logarithms are \(O_B(\tau_l^2)\).
In \eqref{height} the normalised linear error, including the integer
adjustment, is \(O_B(\tau_l(1+N)/N_l)=\negli\).

Consequently the later functional, to this precision, is
\[
 \frac{s}{N_l^2}\int_0^\infty g_l(t)\frac{dt}{t}
 +\frac{R_l}{N_l}\eta_l\big(\log(1-i\sigma_l y)\big)
 -i\sigma_l\left(\frac{s\log(1+p_l)}{N_l^2}-\frac{R_l}{N_l}\right)\eta_l(y).
\]
In its part linear in the measure, the first-order coefficient vanishes
by \(\int B_l=\log(1+p_l)\). In fact, the coefficients of
\(\eta_l(y^2)\) and \(\eta_l(y^3)\) in that part are respectively
\[
 -\frac{\sigma_l^2}{2N_l^2}(sJ_l-R_l N_l)=-\frac12,\qquad
 a_l=\frac{\ii\sigma_l^3}{6N_l^2}
       \left(2R_lN_l-s\int_0^\infty t^2 B_l(t)\dd t\right).
\]
Thus \(a_l\) is purely imaginary of size \(O_B(\sigma_l)\).
The fourth-order remainder in the exponential at real \(t\) is
bounded on the spatial disk by
\(C_B(\sigma_l t)^4\e^{B\sigma_l t}\).
Integrating with \(B_l(t)/t\) and adding the Taylor remainder of
the cross term gives first kernel \(O_B(\sigma_l^2)\), since
\((s p_l+R_lN_l)\sigma_l^2/N_l^2=O(1)\).

For the nonlinear part set \(w=B_l(t)\eta_l(e^{i\sigma_l t y}-1)\).
Both \(w\) and its first directional derivative are bounded by
\(C_B p_l e^{-t/2}\sigma_l t\). At symmetry \(w\) itself has the
sharper bound \(C_B p_l e^{-t/2}\sigma_l^2 t^2\). Thus
\(\log(1+w)-w\) costs \(O_B(v)\) in both kernels after integration and
normalisation, while the first kernel at symmetry costs
\(O_B(v\sigma_l)\). These estimates prove the stated decomposition.

\end{proof}

We shall also need the following specific linear coefficient, for \(l>0\),
\begin{align}
 H_l^*&=\sum_{k\le K}\frac{k b_k\e^{-kd_l}}{D_k}
 -\sum_{g<l}\frac{N_g}{\e^{d_l-d_g}-1}
 +\sum_{j>l}\frac{N_j}{\e^{d_j-d_l}-1},\qquad
 \frac{\tau_l(H_l^*-H_l)}{N_l}=\negli .\label{radial}
\end{align}
To see this, take each measure to be \(\delta_0\) and differentiate
its normalised first kernel in the new spatial point at zero. In the
exact formula this gives \(\ii\tau_l(H_l^*-H_l)/N_l\) up to the
exponentially damped high terms. In the integral expression in the proof
it is zero, since the nonlinear part starts at order two. Cauchy's
estimate on the remainder gives \eqref{radial}.

\section{Choosing the complex displacement}\label{trans}

In block \(l\) let \(\nu_l\) be the symmetric mean clipped empirical
law of Section~\ref{ensemble} with full size \(N_l\). Fix \(R\)
large but independent of \(n\). Use \(T_l(x)=x+u_l(x)\) for a
holomorphic map, with \(T_\#\mu\) denoting the list of image measures.
Put
\[
 J_l^T(x,y)=\log(1+D_yu_l(x)),\qquad
 D_yu(x)=\frac{u(x)-u(y)}{x-y},
\]
using the derivative on the diagonal. Define
\[
 \mathcal R(\mu)=\mathcal F(T_\#\mu)
 +\sum_l N_l^2\left(\tfrac12\mu_l(x^2)+
              \iint J_l^T(x,y)\,d\mu_l(x)d\mu_l(y)\right).
\]
The diagonal terms give exactly the scalar Jacobian factors.
More precisely let \(x_{lj}\) be the source lists, \(\mu_l\) their
empirical probabilities and
\(z_{lj}=\exp(-d_l+i(P+\tau_l T_l(x_{lj})))\). Use \(F\) from \eqref{density}. The direct product identity is
\[
 F\prod_{l,j}T_l'(x_{lj})=
 C_{\rm al} e^{\mathcal R(\mu)}
 \prod_l \left[
 \tau_l^{N_l(N_l-1)}\,
 e^{-N_l\sum_j x_{lj}^2/2}
 \prod_{i<j}(x_{li}-x_{lj})^2\right],
\]
where the aligned constant is
\[
 C_{\rm al}=\prod_l e^{N_lH_ld_l}
   \prod_k D_k^{b_k}
   \prod_{g<l}(1-e^{-(d_l-d_g)})^{N_gN_l}.
\]
 Indeed the
common rotation \(P\) cancels by homogeneity. Each within-block pair
is a complex sine square, whose quotient by the real scaled squared
difference extends analytically across the diagonal. Its two factors
are accounted for by the final term of \(\mathcal F\) and by the
off-diagonal terms of the double integral of \(J_l^T\). The common rotation will require an additional Jacobian below.

\head{Cancelling the first variation.} On the closed
disk of radius \(b=16R\) take continuous complex functions holomorphic in
its interior, with the supremum norm and the maximum over all blocks.
This space is complete by local uniform convergence of holomorphic
functions. For \(Hf=(f-f(0))/x\), the maximum modulus principle gives
\[
 \|Hf\|\le2\|f\|/b,\qquad
 \|D_yu\|\le2\|u\|/(b-R)\quad(|y|\le R).
\]
Use \(B=10b\) in Lemma~\ref{localest}. In the normalised gradient of \(\mathcal F\)
remove the potential \(-z^2/2\) in every block and the term
\(\eta_0(y)z\) in the top block. Denote the rest by \(G_l(\eta;z)\),
represented modulo constants. Write \(\Pi_l=1\) for later blocks and
\(\Pi_0 h=h-\nu_0(h)\).

For clarity, \(G_l(\eta;z)\) is the first kernel of the
\emph{exact} functional \(\mc F\) after these subtractions. It
includes the small terms coupling different blocks.
On the subspace \(\nu_0(u_0)=0\) solve
\[
 u_l=\Pi_l H\left[-u_l^2/2+G_l(T_\#\nu;x+u_l)
           +2\int J_l^T(x,y)\,d\nu_l(y)\right].
\]
The removed top mean vanishes on this subspace. In fact the normalised first variation of \(\mc R\) at \(\nu\)
is the expression inside the square brackets minus \(xu_l(x)\),
modulo constants. Division of the nonconstant part by \(x\)
explains \(H\) and leaves a possible linear term at the top.
The linear contribution
of \(D_yu_l\) to the map has norm at most \(16/[b(b-R)]<1/8\).
On a ball of radius \(\epsilon\), the remaining nonlinear terms from
the logarithm and the square have Lipschitz constant \(O_R(\epsilon)\).
The composed gradient has Lipschitz constant \(o_R(1)\). In detail,
the change of the spatial variable uses Cauchy on the first kernel,
while the change in a pushed measure uses the second kernel integrated
along a linear interpolation of the image measures. Against a difference
of pushed probabilities the relevant term for a second kernel \(K_{lj}\)
at an interpolated measure is
\[
 \frac{N_j}{N_l}\int
 \big[K_{lj}(z,T_j(y))-K_{lj}(z,\widetilde T_j(y))\big]\,d\nu_j(y).
\]
Its absolute value is at most \(N_j/N_l\) times the supremum of
the spatial derivative in the second variable times
\(\|u_j-\widetilde u_j\|\). This uses no continuity of image
measures in total variation. The factor \(N_j/N_l\)
appearing for block \(j\) cancels on the diagonal. Off the diagonal the
kernel is negligible even after summing the count ratios. With
\(u,\tilde u\) in the ball, this bounds the difference of the
two composed gradients in block \(l\) by
\[
 C_R\big(\delta_l\|u_l-\tilde u_l\|+
          \epsilon_M \max_j\|u_j-\tilde u_j\|\big),
 \quad
 \delta_0=\rho,\quad\delta_l=\sigma_l+v\ (l>0),
 \quad\epsilon_M=\negli.
\]
Here the top mean term has already been removed. Without this
subtraction its second kernel would be of order one.

Choose \(\epsilon\) small, then \(M\) sufficiently large. The map has
Lipschitz constant below \(1/2\) and its value at zero tends to zero. Thus it maps the ball into itself.
The fixed point is unique in the ball. Applying the same estimates
blockwise and absorbing the diagonal Lipschitz term gives
\[
 \|u_0\|\ll_R \rho,\qquad \|u_l\|\ll_R\sigma_l\quad(l>0).
\]
For the second bound one uses the sharper first kernel at the symmetric
reference. On radius \(4R\) the same estimates hold for the first two
derivatives by Cauchy. In these blockwise bounds the off-diagonal terms are negligible even
when the other displacements are only bounded by the fixed ball radius. The transformation
\(u_l(z)\mapsto-\overline{u_l(-\bar z)}\) preserves the equation by
symmetry of each reference measure and the real parameters. This
proves \(T_l(-x)=-\overline{T_l(x)}\) and \(\mathcal R(\nu)\in\mathbb R\).
The first variation of \(\mathcal R\) at \(\nu\) is zero on zero-mass
directions in later blocks. Its normalised top gradient is affine
with slope \(\beta=O_R(\rho)\), because the projection subtracts only
a constant after applying \(H\).

For a later block the only leading term beyond the linear operator
\(\mathcal L u=2H\int D_yu\,d\nu_l(y)\) is \(a_l x^2\). Indeed
\[
 (1-\mathcal L)u_l=a_l x^2+O_R(\sigma_l^2+v\sigma_l)
\]
by the symmetric gradient estimate, the Hessian bound on \(E_l\), the
cubic substitution error and the square terms. A negligible error is
absorbed here because the smallest \(\sigma_l\) is bounded below by
an inverse power of \(T\). Since \(\mathcal L(x^2)=2\) and
\(\mathcal L(1)=0\), the bounded inverse gives
\[
 u_l(x)=a_l(x^2+2)+O_R(\sigma_l^2+v\sigma_l),\qquad
 J_l^T(x,y)=a_l(x+y)+O_R(v)
\]
on the bidisk of radius \(4R\), also at coincident arguments. The
additive term \(a_l(x+y)\) integrates to zero against two zero-mass
directions.

\head{Controlling fluctuations.}
For a source list write \(A_l=N_l(\mu_l-\nu_l)\),
\(g_0=A_0(x)\) and
\[
  Y_l=\sum_{j\ge1}\frac{|A_l(x^j)|}{(2R)^j}.
\]
Take the exact single-block slices
\[
  \Xi_l(\mu_l)=\mathcal R(\nu_0,\ldots,\mu_l,\ldots,\nu_L)
             -\mathcal R(\nu)
       -\mathbf1_{l=0}(N_0\beta g_0+g_0^2/2).
\]
Then
\[
  \mathcal R(\mu)=\mathcal R(\nu)+N_0\beta g_0+g_0^2/2+
            \sum_l \Xi_l(\mu_l)+E(\mu),
\]
\[
  |\Xi_0|\ll_R \rho Y_0^2,\qquad |\Xi_l|\ll_R vY_l^2\ (l>0),\qquad
  |E|\le\epsilon_M\sum_l Y_l^2
\]
with \(\epsilon_M\) negligible. For the slice bounds integrate the
second derivative along the path from \(\nu_l\) to \(\mu_l\).
In the top block the difference between \(T_0(x)T_0(y)\) and \(xy\)
is \(O_R(\rho)\). In the later blocks use the cancellation in \(J_l^T\).
To estimate \(E\), change one block at a time and subtract the
corresponding single-block change. The fundamental theorem of calculus
twice bounds the remainder by the sum of mixed second kernels paired
with \(A_l\otimes A_j\). More explicitly, if \(K(x,y)=\sum c_{ab}x^ay^b\) is one
of the normalised kernels bounded by \(C\) on the bidisk of
radius \(4R\), Cauchy's estimate gives
\[
 \left|\iint K\,dA_l\,dA_j\right|
 \le C\sum_{a,b\ge1}\frac{|A_l(x^a)||A_j(y^b)|}{(2R)^{a+b}}
 = C Y_lY_j.
\]
The zero total masses eliminate every term with \(a=0\) or \(b=0\).
This applies throughout the segments of probabilities, including
lists padded by zeros. Summing uses \(2Y_lY_j\le Y_l^2+Y_j^2\). Finally
\[
 \Xi_l(({-\mathrm{id}})_\#\mu_l)=\overline{\Xi_l(\mu_l)}\quad(l>0).
\]
Indeed reflection in the varying block reflects all the
source measures, as each fixed \(\nu_j\) is symmetric. The
transport maps then conjugate the node values and every analytic
logarithm. This will make the mean of each later slice real.

\head{Centring the top replacement.}

One can arrange that the top replacement is exactly at the centre.
First finish the preceding argument with the constraint
\(\nu_0(u_0)=0\). Then set \(c=\tau_0 u_0(0)\) and use
\[
 \widehat u_l(x)=u_l(x)-c/\tau_l,\qquad
 \widehat T_l(x)=x+\widehat u_l(x)
\]
in every block, including the top block. Here \(c\) is purely
imaginary. This operation makes \(\widehat u_0(0)=0\).
For \(l>0\), \(|c|/\tau_l\) is negligible by scale separation.
The derivative estimates, symmetry and divided differences persist.
The new top displacement need not have zero \(\nu_0\)-mean.
There is no second application of the fixed point equation to it.

On the entire source box and on lists with inserted zeros every
node is multiplied by the same positive number \(\lambda=e^{-ic}\).
The power sums acquire a factor
\(\lambda^{\sum k b_k}\) in their product and the height monomial
acquires \(\lambda^{-\sum_lN_lH_l}\). The exponents cancel by
the degree identity. All node ratios and all scalar derivatives
are unchanged. This also holds at the level of the logarithm,
since the change in each power-sum logarithm is real. In particular
\(\mathcal R\) as a functional of the source probabilities,
\(\mathcal R(\nu)\), its slices and the slope \(\beta\) are unchanged.
This invariance uses both the low and high powers and all
the height factors. The high product alone is not invariant.
Henceforth use these normalised displacements,
with hats suppressed, before applying any cutoff. No invariance
of the transition region under the translation is assumed.

\section{A contour chosen in two stages}\label{contour}

All real variables initially range over \(\R/(2\pi\mathbb Z)\).
We denote shortest distance by \(|\cdot|_{\T}\), using shortest
representatives for local differences. Write \(\theta_i\) for the
undeformed angles. We use nodes
\[
 z_i=\exp\big(-d_{l(i)}+\ii(\theta_i+\Delta_i)\big)
\]
with complex \(\Delta_i\). First deform the top variables using
only the top angles. For each fixed choice of those angles we then
deform the other circles separately. Let \(\mc J\) denote the
determinant for the first deformation times the product of the
one-dimensional derivatives for the second.

\begin{lemma}[Iterated integration]\label{iterate}
For a periodic, continuous, piecewise smooth top displacement with
bounded first derivatives on finitely many pieces, and periodic smooth
later displacements in their own angles depending measurably on the
top angles, one has for any Laurent polynomial \(G\)
\[
 \ct G=\int G(z)\mc J\,\frac{d^r\theta}{(2\pi)^r},
\]
provided the displacements and the indicated derivatives are bounded.
\end{lemma}
\begin{proof}
At fixed top angles the integral on each later circle annihilates
all nonzero powers by taking a primitive, and integrates the constant
to one. The resulting Laurent polynomial in the top nodes is independent
of the later contours. For the top variables use the homotopy
\(\theta\mapsto\theta+t\Delta\) for \(0\le t\le1\).
The product of the Laurent polynomial in the exponentials and
the complex angular volume form is closed. Apply Stokes' theorem on
each smooth piece times \([0,1]\). Shared faces cancel by continuity
and opposite torus faces cancel by periodicity. This proves the identity
for the piecewise smooth regions used below. In particular no derivative
of the later choice of centre in a top variable is required.
\end{proof}

\head{A centre in a short arc.}
Put \(b=R\tau\). Let \(w\) be the least radius of a circular ball
containing at least \(0.9N\) top angles. Moving all angles by at most
\(\epsilon\) changes \(w\) by at most \(\epsilon\).
Use an odd, \(2\pi\)-periodic function \(\psi\) given on \([0,\pi]\)
by \(\min(x,b,\pi-x)\).
For \(w<b/8\) select any centre \(c\) of an arc of radius \(b/8\)
containing at least \(0.9N\) points. Define \(P_b\) near \(c\) by
\begin{equation}\label{center}
         \sum_{i\in I_0}\psi(\theta_i-P_b)=0.
\end{equation}
On \([c-b/2,c+b/2]\) the sum decreases with slope at most
\(-0.8N\) wherever differentiable, because the selected points are
in the linear part. At \(c\pm b/3\) it has opposite signs since
\(0.9(1/3-1/8)>0.1\). Thus the root is within \(b/3\).
Two such centres are within \(b/4\) by overlap. Along the segment
between the two candidate roots the first selected set stays in
the linear range since \(1/8+1/4+1/3<1\). This proves uniqueness
of the choice. Locally the same strict qualifying arc may be used,
giving a Lipschitz constant at most \(1/0.8\) in the maximum norm.
The centre is equivariant under rotation. Its piecewise affine
derivatives satisfy
\[
       \sum_i \partial_i P_b=1,\qquad
       \sum_i|\partial_i P_b|\le 1/0.8 .
\]

Choose a smooth even cutoff equal to one on \([-R,R]\) and zero
off \((-2R,2R)\), with values in \([0,1]\). Write \(\widetilde u_l\)
for its product with the centred \(u_l\), extended by zero.
For \(i\in I_0\) set
\[
 \Delta_i=\tau\chi\,\widetilde u_0((\theta_i-P_b)/\tau),
 \qquad \chi=\max(0,\min(1,2-16w/b)),
\]
with zero displacement where \(\chi=0\).
This is piecewise smooth and continuous. The maximum absolute row
sum of the derivative of \(\Delta\) is \(O_R(\rho)\) since
\(\chi\) has Lipschitz constant \(16/b\).
All partitions into pieces here can be taken finite for fixed \(n\).
Indeed, after choosing local lifts and the order of the angles,
\(2w\) is the minimum length of a consecutive arc covering the
required number of points. The balance equation is affine on each
choice of pieces of \(\psi\), with denominator bounded away from zero.
The cutoff vanishes near the ends of the chosen angular representatives.

\head{The centre for the later circles.}
Call \(w<b/16\) the narrow case. Here take \(P=P_b\), and retain
a top label if \(|\theta_i-P|_{\T}\le R\tau\). At least \(0.9N\)
labels are retained. In the wide case \(w\ge b/16\) declare
every top label exceptional. For this case let
\[
 d(x)=\min(|x|,\rho^{-1}),\qquad
 P=\theta_j\quad\text{minimising}\quad
 \sum_{i\in I_0}d(|\theta_i-\theta_j|_{\T}/\tau)^2
 \quad (j\in I_0).
\]
Break ties by least index. This measurable choice is used only for
the later contours and for comparison. It need not agree with
\(P_b\) in the transition where \(0<\chi<1\).

For \(i\in I_l,\ l>0\), use
\[
 x_i=(\theta_i-P)/\tau_l,\qquad
 \Delta_i=\tau_l\widetilde u_l(x_i)
\]
and retain the label for \(|x_i|\le R\).
Use the same definition of \(x_i\) at the top with \(\tau_0=\tau\).
Denote by \(m_l\) the number of exceptional labels in block \(l\).
Thresholds can be assigned either way on null sets. Positive
thresholds for \(w\) here force a fixed difference of two angles.
In the narrow region each affine piece of \(P_b\) has individual
slope at most \(1/(0.8N)<1\) by \eqref{center}, so a fixed offset
is also null. Later thresholds are null by conditioning.

\head{Jacobian and the real coordinates.}
In the narrow case put \(u'_i=\widetilde u_0'(x_i)\) for the top
derivatives. The top determinant is
\begin{equation}\label{jac}
 \prod_{i\in I_0}(1+u'_i)\,B_{\rm jac},\qquad
 B_{\rm jac}=\sum_{i\in I_0}\frac{\partial_i P}{1+u'_i}
            =1+O_R(\rho).
\end{equation}
This follows from the rank-one determinant formula applied to
\(\operatorname{diag}(1+u'_i)-(u'_i)_i(\partial_j P)_j\).
In the wide case the row norm bound and Hadamard's inequality
give \(|\mc J_{\rm top}|\le\exp(O_R(\rho N))\).
Later derivatives are \(1+\widetilde u_l'(x_i)\).

In the narrow case write \(\psi_*(x)=\psi(\tau x)/\tau\). The
retained trace is
\[
 g=\sum_{\rm retained\ top} x_i
       =-\sum_{\rm exceptional\ top}\psi_*(x_i),\qquad |g|\le Rm_0 .
\]
Eliminate one retained coordinate. In \(P\) and the remaining \(N-1\)
scaled coordinates, the absolute determinant for the original angles is
\[
          \tau^{N-1}\abs{\sum_{i\in I_0}\psi_*'(x_i)}
                  \le N\tau^{N-1}.
\]
Indeed the eliminated coordinate equals minus the sum of the other
clipped values. Adding the corresponding multiples of their rows
to its row gives the formula. The change is one-to-one on its image
up to the cuts, by uniqueness of \(P\). For \(m_0=0\) the determinant
is \(N\tau^{N-1}\), the trace is zero and the image is the circle
times a region \(\Omega_0\) of this trace slice. It lies inside the
box of radius \(R\) and contains the trace-zero box of radius \(R/32\).
For the latter inclusion all points fit in an arc of radius \(b/32\)
and their mean solves \eqref{center}. The later real coordinates
at fixed top angles have factors \(\tau_l\) per label.

\section{The central integral}\label{mainmass}

Let \(\Omega\) be the region where every label is retained.
In real coordinates this is the product of the rotation, \(\Omega_0\)
and the later boxes of radius \(R\). Write \(Z_0^\circ\) for the
integral of \(w_N\) on \(\Omega_0\) with the eliminated-coordinate
measure. For \(l>0\) let \(Z_l^\circ\) integrate \(w_{N_l}\) on
\([-R,R]^{N_l}\), with Gaussian parameter \(N_l\).
Take expectations under the product of these normalised laws.
By Section~\ref{ensemble} there are fixed \(a>0,\ C<\infty\) with
\(\E\exp(aY_l^2)\le C\) for every block. Each \(Z_l^\circ\) is
bounded above and below by constant multiples of its full compact
integral. The later laws are symmetric under simultaneous negation
of their coordinates. Consequently \(\E\Xi_l\) is real for \(l>0\).

Define the common positive normalisation
\begin{equation}\label{mass}
 \mc M_f=C_{\rm al}
   \exp\left(\mc R(\nu)+\sum_{l>0}\E\Xi_l\right)
    \frac{2\pi N}{\tau}\prod_{l=0}^L
       \frac{\tau_l^{N_l^2} Z_l^\circ}{(2\pi)^{N_l}} .
\end{equation}
The exponent \(N_l^2\) combines \(N_l(N_l-1)\) from the squared
differences and \(N_l\) real angular scales. At the top the free
rotation replaces one scale, giving the factor \(2\pi N/\tau\).

\begin{lemma}\label{interior}
With normalised angular measure \(d\omega=d^r\theta/(2\pi)^r\),
\[
 \int_\Omega F\mc J\,d\omega=(1+o(1))\mc M_f,\qquad
 \int_\Omega |F\mc J|\,d\omega=(1+o(1))\mc M_f .
\]
\end{lemma}
\begin{proof}
The identity of Section~\ref{trans} and \eqref{jac}, with \(g_0=0\),
give the first ratio as \(\E\e^Z\) and the second as \(\E|\e^Z|\),
where
\[
 Z=\sum_{l>0}(\Xi_l-\E\Xi_l)+\Xi_0+E(\mu)+\log B_{\rm jac}.
\]
For \(X_l=\Xi_l-\E\Xi_l\) independence gives
\(\E|\sum X_l|^2=\sum\E|X_l|^2=O_R(Lv^2)=o(1)\).
To justify exponentiation, each
\(W_l=\pm\Re X_l\pm\Im X_l\) has zero mean and is bounded by
\(C_R v(Y_l^2+1)\) in modulus. For fixed \(t>0\),
\(|\e^x-1-x|\le x^2\e^{|x|}/2\) gives
\(\E\e^{tW_l}\le1+O_{R,t}(v^2)\).
Summing the four sign choices after multiplying the expectations
yields \(\E\exp(t|\sum X_l|)\le4\exp(O_{R,t}(Lv^2))\).
The remaining absolute error is at most
\(C_R\rho(1+Y_0^2)+\epsilon_M\sum_lY_l^2\)
with \(\epsilon_M=\negli\). It tends to zero in \(L^2\) and
its exponential at each fixed positive multiple has expectation
\(1+o(1)\) by convexity and the common exponential moment.
Thus \(\E|Z|^2=o(1)\), \(\E\e^{2|Z|}=O_R(1)\), and
\(\E|\e^Z-1|=o(1)\) by Cauchy--Schwarz.
\end{proof}

\section{Comparing with a list of retained coordinates}\label{exterior}

For each point of the real angular domain make a second list of
nodes, denoted by a circle superscript. Keep all retained nodes and
replace each exceptional node in block \(l\) by
\(\exp(-d_l+\ii(P+\tau_l T_l(0)))\).
Its real phase relative to \(P\) is zero, and its modulus at the top
is exactly one. Define \(F^\circ\) by the formula for \(F\) on this
second list with one modification. Each within-block pair incident
to at least one exceptional coordinate receives the constant
\(\tau_l^2\) in place of its two factors. Only the scalar derivatives
of retained nodes are included in \(\mc J^\circ\). Put
\[
 D_*=\sum_{l>0}N_l m_l,\qquad \mc U=Nm_0+D_* .
\]
In particular \(D_*=O(vM)\). This convention does not set any
discarded squared difference to zero.

\begin{proposition}[Pointwise loss]\label{point}
For sufficiently large fixed \(R\), followed by sufficiently large
\(n\), and \(\mc U>0\), one has
\begin{equation}\label{loss}
               |F|\le \exp(-c R^2\mc U)\,|F^\circ|
\end{equation}
with \(c>0\) independent of \(R,n\).
\end{proposition}

We prove this in Sections~\ref{high} and~\ref{low}. In making
comparisons we can assume nonzero actual factors. A common vanishing
factor gives zero on both sides, and a vanishing actual factor gives
the bound immediately. Reference power sums with \(b_k>0\) are
nonzero by the local logarithm bounds, since the reference uses
source lists in \([-R,R]\) padded with zeros.

\head{Coordinates for the comparison.}
Write
\[
 z_i=\exp(-d_{l(i)}+s_i+\ii(P+\varphi_i)),\qquad
       \varphi_i=\theta_i-P+a_i\pmod {2\pi}.
\]
Then uniformly
\[
 |s_i|+|a_i|\ll_R
 \begin{cases}\tau\rho& i\in I_0,\\
        \tau_l\sigma_l=d_l\sigma_l^2 &i\in I_l,\ l>0 .
 \end{cases}
\]
The same shift bounds hold on the reference list with undeformed
exceptional angles set equal to \(P\). Call a top point far when
\(|\varphi_i|_{\T}>M^{-0.90}\), and a later point severe when
\(D(\varphi_i)\ge d_l\). Denote their respective counts by
\(b_{\rm far}\) and \(b_{\rm sev}\). They are all exceptional for
large \(n\). These counts will measure the cost of a changed earlier
coordinate against many retained later coordinates.

\section{High powers and the first block}\label{high}

Write \(u_k=k\tau\), and introduce the even periodic function
\[
 \Phi(x)=\sum_{k>K} b_k(1-\cos(u_k x)).
\]
For \(|\tau x|\le\pi\), by \eqref{highfloor}, \eqref{moments}
and the definition of \(\tau\),
\begin{align}
 \Phi(x)&\gg N^2d(x)^2,\qquad
 \Phi(x)=N^2x^2/2+O(N^2\rho^2 x^4),\nonumber\\
 \sum_{k>K} b_k u_k |\sin(u_k x)|&\le\sqrt{2N^2\Phi(x)}.\label{highPhi}
\end{align}
Here \(d(x)=\min(|x|,\rho^{-1})\) as above. The last inequality
uses Cauchy--Schwarz and \(\sin^2 y\le2(1-\cos y)\).
For \(|x|\ge R\) in this range we have \(\Phi(x)\ge N^2R^2/4\).
Use the expansion up to a sufficiently small fixed multiple of
\(1/\rho\) and the lower bound beyond it.

Centre each list of high powers
by its own top mean \(\bar s=N^{-1}\sum_{i\in I_0}s_i\), and define
\[
 L_{\rm hi}=\sum_{\substack{k>K\\ b_k>0}} b_k\log\left|
               e^{-k\bar s} S_k/N\right|.
\]
Use a circle superscript for the reference. In this section alone
all pair sums range over top labels. A prime restricts the sum to
pairs touching an exceptional point (an outlier).

For each such frequency put \(q_i=e^{k(s_i-\bar s)}\).
The squared centred modulus is
\[
 \left(\frac{\sum q_i}{N}\right)^2
 -\frac{2}{N^2}\sum_{i<j}q_iq_j
       (1-\cos(k(\theta_i-\theta_j+a_i-a_j)))
 +O(T^{10}e^{-kd_1/2}).
\]
Here all later nodes have depth \(\ge d_1(1-o_R(1))\), and the
top mean is negligible compared with \(d_1\). With \(u=u_k\) the
reference square is \(1+O_R(u^2)+O(T^{10}e^{-kd_1/2})\). The
reciprocal differs from 1 by the same order. Use the log ratio bound
by half the difference of squares divided by the reference square.
The following details ensure that the comparison keeps its dependence
on \(m=m_0\).
\begin{itemize}

\item Only \(m\) uncentred shifts change, so the mean shift changes
  by \(O_R(m\tau\rho/N)\). The sum of absolute changes of the
  exponents in the \(q\) list is \(O_R(mu\rho)\), and each exponent is \(O_R(u\rho)\).
  The sums of the exponents vanish. The mean value theorem applied to
  \(e^z-1-z\) bounds the radial square difference by
  \(O_R(mu^2\rho^2/N)\).
\item On unchanged pairs, the difference of the weights is
  \(O_R(mu\rho/N)\) and the common angular deficit is \(O_R(u^2)\).
  After the normalisation by \(N^2\), the total of these and the
  preceding errors summed with \(b_k\) is \(o_R(1)Nm\) since \(\sum_{k>K}b_k u_k^2=N^2\) and \(\max_{b_k>0}u_k=o(1)\).
\item On a changed pair put \(x=x_{ij}=(\theta_i-\theta_j)/\tau\) with the
  shortest representative. The shift in the deficit costs at most
  \(C_R(u\rho|\sin(ux)|+u^2\rho^2)\). The changes due to \(q_iq_j\)
  and the reference denominator cost at most a further
  \(o_R(1)(1-\cos(ux))\) in the deficit. Summing over the band gives
  \(o_R(1)(\Phi(x)+N^2)\) by the sine bound. For the reference pair
  \(\Phi(x^\circ)=O_R(N^2)\).
\end{itemize}
There are at most \(Nm\) changed pairs. It follows that
\[
 L_{\rm hi}-L_{\rm hi}^{\circ}
 \le -\frac{1-o_R(1)}{N^2}\sum_{i<j}' \Phi(x_{ij})
     +\frac1{N^2}\sum_{i<j}' \Phi(x_{ij}^{\circ})
     +o_R(1)Nm+o(1).
\]
The final \(o(1)\) allows the exponentially damped later nodes even
when no top point changes.

In the narrow region use \(x_i=(\theta_i-P)/\tau\).
The clipped centre gives \(m\le N/10\) and
\(|\sum_{\rm in} x_j|\le Rm\). For each outlier \(i\), expanding the
cosine of a difference and writing `in' for the retained set gives
\[
 \sum_{j\ {\rm in}}\big(\Phi(x_i-x_j)-\Phi(x_j)\big)
 \ge (0.9-o_R(1))N\Phi(x_i)
       -(Rm+o_R(1)N)\sqrt{2N^2\Phi(x_i)}.
\]
Indeed the sum of inlier cosines is at least \(0.9N-O_R(Nu^2)\)
and the absolute sum of their sines, with the sum taken before the
absolute value, is at most \(uRm+O_R(Nu^3)\). By the lower bound on
\(\Phi(x_i)\), the subtracted term is at most
\((\sqrt{8}/10+o_R(1))N\Phi(x_i)\). The reference deficit of two
outliers vanishes. The factor \(1-o_R(1)\) on actual deficits
only adds an \(o_R(1)Nm\) error on the reference side, since each
reference pair costs at most \(O_R(N^2)\) before division by \(N^2\). In the wide region every reference
deficit vanishes.

The logarithm of a changed top same-block factor over its assigned
\(\tau^2\) is bounded by \(C+2\log(1+|x_{ij}|)\), since the shifts
are \(o_R(\tau)\). In the narrow case charge the larger distance to
the centre. The total charge to \(i\) is at most
\(N(C+2\log(1+2|x_i|))\). For any fixed small \(\epsilon>0\)
it is at most \(\epsilon N d(x_i)^2\) by choosing \(R\) sufficiently
large and then \(M\) sufficiently large. Above \(\rho^{-1}\) use
\(T=o(\rho^{-2})\). In the wide region use
\(C_\epsilon+\epsilon d(x_{ij})^2\) per pair. For every top point
at least \(N/10\) other points have separation at least \(R\tau/16\)
in that region. Consequently \(\sum_{i<j}d(x_{ij})^2\gg N^2R^2\),
which absorbs the constant terms. Thus for a fixed \(c>0\) the
combined high and top within-block log ratio is at most
\[
 \begin{cases}
 -cN\sum_{i\ {\rm out}}d(x_i)^2+o(1)&\text{narrow},\\
 -c\sum_{i<j}d(x_{ij})^2+o(1)&\text{wide}.
 \end{cases}
\]
The comparison so far removed the means from the power sums.
Restoring them and including the top height term adds
\[
 \left(\frac{\sum_{k>K}k b_k}{N}-H_0\right)
          \sum_{i\ {\rm out}}(s_i-s_i^\circ).
\]
Its magnitude is
\(O_R((MK+M^{5/3})\tau\rho m/N)=o_R(1)Nm\)
by the exact degree identity.

\head{The role of the wide-case centre.}
Denote the log ratio for the high powers, the top within-block
factors and top heights together by \(L_{\rm top}\). In the narrow
case each exceptional \(d(x_i)^2\) is at least \(R^2\), and each
far one equals \(\rho^{-2}\) since \(\tau/\rho\asymp M^{-1}\).
In the wide case we already have a lower bound of order \(N^2R^2\)
for the pair sum. The minimising choice of \(P\) gives in addition
\[
 \sum_{i<j\ {\rm top}}d(x_{ij})^2
 \ge\frac{N}{2}\min_{j\in I_0}\sum_{i\in I_0}d(x_{ij})^2
 =\frac{N}{2}\sum_{i\in I_0}d(x_i)^2
 \ge \frac{N b_{\rm far}}{2\rho^2}.
\]
The last step uses \(|a_i|=o(M^{-0.90})\). Splitting the saving
between the two bounds in either case gives
\begin{equation}\label{toploss}
 L_{\rm top}\le -c\left(R^2Nm_0+\frac M N b_{\rm far}\right)+o(1).
\end{equation}
In particular this holds even if no arc around the chosen wide-case
centre contains a large fraction of the top block.

\section{Low powers and all remaining pairs}\label{low}

Fix a low frequency \(k\le K\). Put \(r_i=d_{l(i)}-s_i\),
\(A_k=\sum_i\e^{-kr_i}\), and
\[
 H_{ij,k}=\e^{-k(r_i+r_j)}
             (1-\cos(k(\varphi_i-\varphi_j))).
\]
Use the analogous quantities with circle superscripts for the
reference. Since \(|S_k|^2=A_k^2-2\sum_{i<j} H_{ij,k}\), we have
\begin{equation}\label{sqcomp}
 \log\frac{|S_k|}{|S_k^\circ|}
 \le\frac{(A_k-A_k^\circ)(A_k+A_k^\circ)}{2|S_k^\circ|^2}
     -\sum_{i<j}\frac{H_{ij,k}-H^\circ_{ij,k}}{|S_k^\circ|^2}.
\end{equation}
Use this only when \(b_k>0\). For \(i\in I_l,j\in I_g,g<l\),
\(h=r_i-r_j=(1+o_R(1))d_l>0\) and \(r_i+r_j=(1+o_R(1))d_l\).
The exact logarithm of the cross factor is
\begin{equation}\label{cross}
 \log|1-z_i/z_j|=\log(1-\e^{-h})
     +\tfrac12\log\big(1+D(\varphi_i-\varphi_j)^2/(4\sinh^2(h/2))\big).
\end{equation}
The first terms in \eqref{sqcomp} and \eqref{cross} are radial.
All pair terms in the sum in \eqref{sqcomp} will be used at most once.

\head{Radial terms.}
We have uniformly for \(k\le K\)
\[
 A_k,\ A_k^\circ,\ |S_k^\circ|=(1+O_R(\sqrt v))D_k .
\]
Indeed the top error relative to \(D_k\) is \(O_R(K\tau)\).
For each later block the relative error is
\(O_R(p_l\sigma_l kd_l\e^{-kd_l/2})\), using
\(D_k\ge R_l\e^{-kd_{l-1}}\), the shift bounds, and the real
reference angle bound \(R\tau_l+O_R(\tau_l\sigma_l)\).
The sum is \(O_R(\sqrt v)\) since
\(\sigma_l\ll\sqrt v R_l/\sqrt M\) and \(\sum_{l>0}p_lR_l\le r\).
For actual \(A_k\) the real angles are irrelevant.

The top radial changes cost \(O_R(m_0\tau MK/N)=o_R(1)Nm_0\).
For each changed later point the linear part is
\[
 (s_i-s_i^\circ)\sum_{k\le K} k b_k e^{-kd_l}/D_k.
\]
Indeed the radial prefactor \((A_k+A_k^\circ)/(2|S_k^\circ|^2)\)
is \((1+O_R(\sqrt v))/D_k\). The absolute error in linearising one
changed radius is bounded by
\(C_R k^2d_l^2\sigma_l^4\e^{-kd_l/2}\), using the second derivative
of the exponential between the two shifts and zero. By \eqref{decay}
the Taylor error costs \(O_R(M\sigma_l^4/R_l)\) and the prefactor
replacement costs \(O_R(\sqrt v M\sigma_l^2/R_l)\). Both are
\(o_R(N_l)\) per changed point.

For a cross pair from \(g<l\), the radial logarithm is
\(\log(1-e^{-h})\) with \(h=d_l-d_g-s_i+s_j\), \(i\) the later
endpoint. Its first derivative is \(1/(e^h-1)\), with second
derivative \(O(d_l^{-2})\). A changed later point costs
\(O_R(R_l\sigma_l^4)=o_R(N_l)\) beyond the linear term. When only
the earlier point changes, bound its whole change and the corresponding
linear term by \(O_R(d_g/d_l)\) per pair, or \(O_R(\tau/d_l)\)
at the top. These ratios are negligible uniformly, so the sum of
such errors is \(o_R(1)\mc U\). For two changed endpoints, expand both logarithms at \(d_l-d_g\).
The earlier shifts divided by \(d_l\) are negligible, hence
\(o_R(\sigma_l^2)\). The quadratic error per pair is still
\(O_R(\sigma_l^4)\).

Combining the linear contributions gives \(H_l^*\) of
\eqref{radial} per changed later point, multiplied by
\(s_i-s_i^\circ\). The height factor contributes
\(-H_l(s_i-s_i^\circ)\). Since \(|s_i-s_i^\circ|\ll_R\tau_l\sigma_l\),
\eqref{radial} bounds the difference by \(o_R(N_l)\).
Thus all radial terms including the later heights have total upper
bound \(o_R(1)\mc U\). The top heights were included in \eqref{toploss}.

\head{Angular terms of pairs in different blocks.}
Select a cross pair if its later endpoint is exceptional, or if
its earlier endpoint is severe or far. For \(a=d_l\), on
\(1/a\le k\le 2/a\) one has
\[
 |S_k^\circ|\le(1+O_R(\sqrt v))D_k\le 2R_l ,
\]
since blocks beyond \(l\) are exponentially damped and \(N_l=o(R_l)\).
The global bound is \((1+O_R(\sqrt v))r\).
In Lemma~\ref{angular} take \(C_k=|S_k^\circ|\),
\(t=r_i+r_j,\ h=r_i-r_j\). Thus for every selected pair the
actual angular term in \eqref{cross} minus its actual deficit in
\eqref{sqcomp} summed with \(b_k\) is at most
\(-c[V_{d_l}(u)+(M/R_l^2)U_{d_l}(u)]\),
where \(u=\varphi_i-\varphi_j\). Define
\[
 \mc P=\sum_{\rm selected}
   \left(V_{d_l}(u)+\frac{M}{R_l^2}U_{d_l}(u)\right).
\]
The reference angular cross term is subtracted and is nonnegative.
Its power deficit enters with a positive sign and still needs a bound.

For a selected pair with later point replaced, the reference angular
separation is \(O_R(\tau_g)\), including \(g=0\). Its power deficit
costs at most \(C_R M\tau_g^2/(R_l^2d_l^2)\) by \eqref{decay} with \(j=h=2\). The sum is \(o_R(1)D_*\), since \(\tau_g/d_l\) is negligible
uniformly and all count ratios are polynomial in \(T\). When the
later point is retained, the reference separation is \(O_R(\tau_l)\),
which costs \(O_R(M\sigma_l^2/R_l^2)=O_R(v)\) per pair, hence
\(O_R(v\sqrt M)(b_{\rm sev}+b_{\rm far})\) in total.

For a changed cross pair that was not selected, the later point is retained. The
earlier point has actual and reference real angular separation
from the centre bounded by \(C d_g\), or \(C M^{-0.90}\) at the top.
Write \(\kappa_g\) for these respective bounds. The change of the angular
cross logarithm is \(O_R(\kappa_g/d_l)\), since its derivatives in the
angular and depth variables are \(O(1/d_l)\). The change of the
power deficit, including its radial multiplier, is
\(O_R((M/R_l^2)\kappa_g/d_l)\) by \eqref{decay} with \(j=1,h=2\) and the
Lipschitz inequality for cosine. There are at most
\(r\sum_l m_l\le(r/N_{\min})\mc U=O(T^6)\mc U\) such pairs.
Thus negligible errors per pair sum to \(o_R(1)\mc U\).
Unchanged pairs cancel.

For within-block pairs touching a replacement discard the actual
power deficit and keep the reference cost. In later blocks the same
second moment bound costs \(O_R(vD_*)\) in total. At the top use
\(1-\cos x\le |x|\) and \(D_k\ge N\). This gives
\(O_R(m_0 \tau MK/N)=o_R(1)Nm_0\).

\head{Within-block factors at later levels.}
For a pair \(i,j\in I_l,\ l>0\), incident to a replacement,
the absolute value of its actual product of two factors is
\[
  4\sinh^2((s_i-s_j)/2)+D(\varphi_i-\varphi_j)^2 .
\]
Since \(|s_i|/\tau_l=o_R(1)\), the log ratio against \(\tau_l^2\)
is at most \(C+2\log(1+D(\varphi_i-\varphi_j)/\tau_l)\).
For each of the \(R_l\) earlier points \(h\), the chord triangle
inequality bounds the last logarithm by
\[
 \log(1+D(\varphi_i-\varphi_h)/\tau_l)
    +\log(1+D(\varphi_j-\varphi_h)/\tau_l).
\]
Average over \(h\). Each connection to an earlier block occurs with
total coefficient at most \(2N_l/R_l\), and there are at most
\(N_l m_l\) changed pairs in block \(l\).
On an unselected connection the later point is retained and the
earlier point is neither severe nor far. Both are then within
\(O(R\tau_l)\) of \(P\), by separation, so the cost is
\(O(1+\log R)\) per logarithm, with an absolute implied constant
for all sufficiently large \(M\) depending on \(R\).

On selected connections, for any fixed \(\eta>0\),
\[
 \log(1+D(u)/\tau_l)\le C_\eta+V_{d_l}(u)
                                  +\eta U_{d_l}(u)/\sigma_l^2 .
\]
For \(D(u)\le d_l\) use \(\log(1+x)\le C_\eta+\eta x^2\).
Otherwise factor out \(D(u)/d_l\) and apply that inequality at
\(1/\sigma_l\). Since \(N_l/R_l=o(1)\) and
\(N_l/(R_l\sigma_l^2)\ll M/R_l^2\), choose \(\eta\) small and
then \(M\) large. The nonconstant terms use at most half the
saving \(c\mc P\). For the constant terms sum the averages per
changed pair before estimating the multiplicity of a connection.
The two logarithms with coefficient two contribute at most
\(4C_\eta\) in constants per changed pair. Altogether the log ratio for the low powers, cross
factors, later within-block factors and later heights satisfies
\begin{align}
 L_{\rm low}\le {}&-c_1\mc P+C(1+\log R)D_*
       +C_R v\sqrt M(b_{\rm sev}+b_{\rm far})+o_R(1)\mc U ,
       \label{lowbound}
\end{align}
where \(c_1>0,C\) are independent of \(R\).

\head{A lower bound on the selected deficits.}
If \(b_{\rm far}>N/10\), then the second term inside the saving
in \eqref{toploss} is \(\gg M\). This covers
\(R^2 D_*+C_R v\sqrt M(b_{\rm sev}+b_{\rm far})=o_R(M)\).
We may therefore suppose \(b_{\rm far}\le N/10\).

Consider level \(l>0\) with at most \(R_l/4\) severe points in
the preceding later blocks \(1,\ldots,l-1\). At least \(R_l/2\)
earlier points are within \(o_R(\tau_l)\) of \(P\), since their
distances are at most \(M^{-0.90}\) at the top or \(O(d_g)\) in
earlier blocks \(g>0\). For an exceptional \(i\in I_l\),
\(|x_i|>R\), so each of these connections has chord distance at
least \(c\tau_l|x_i|\). This uses \(D(u)\ge 2|u|_{\T}/\pi\)
and the \(O_R(\tau_l\sigma_l)\) shift. These pairs are all selected.
They contribute at least
\begin{equation}\label{perlabel}
 c_2\frac M{R_l}\min(1,\sigma_l^2 x_i^2)
       \gg N_l\min(\sigma_l^{-2},x_i^2)
\end{equation}
to \(\mc P\). For a severe \(i\) they also contribute at least
\(c_3 M/R_l\) by its defining chord bound.

If every level satisfies this count condition, split the savings
in half. Since \(\max_{l>0}\sigma_l=o(1)\) and \(R_l\le r\),
\(\mc P\gg R^2D_*+\sqrt M b_{\rm sev}\). At the first level
where the condition fails, more than \(R_l/4\) severe points
from previous levels have already contributed at least \(c_3M/R_l\)
each. These contributions are disjoint because each selected pair
has a unique later endpoint. Thus in this case \(\mc P\gg M\).
Again \(D_*=O(vM)\), \(b_{\rm sev}\le r=O(\sqrt M)\), so the
saving covers \(R^2D_*+C_R v\sqrt M b_{\rm sev}\).

Finally \(v\sqrt M=o(M/N)\), so \eqref{toploss} always covers the
far-point error. In \eqref{lowbound}, take \(R\) large enough that
the logarithmic cost is less than half the available quadratic
saving, then \(M\) sufficiently large depending on \(R\).
The sum \(L_{\rm top}+L_{\rm low}\) is the full log ratio.
Since \(\mc U\ge N_{\min}\to\infty\), this proves
Proposition~\ref{point}.

\section{Summing the exterior integrals}\label{finish}

\begin{lemma}\label{outerint}
For the same \(\mc M_f\) as in \eqref{mass},
\[
              \int_{\Omega^c}|F\mc J|\,d\omega=o(\mc M_f).
\]
\end{lemma}
\begin{proof}
Fix the exceptional labels in all blocks and the narrow or wide
case. Set \(p_l'=N_l-m_l\). In block \(l\) take the list of \(p_l'\)
retained coordinates padded by \(m_l\) zeros, and let \(\mu_l\)
be its empirical probability with denominator \(N_l\).
Write \(w_{p_l'}\) for the unnormalised density from
Section~\ref{ensemble} with the full Gaussian parameter \(N_l\).
The exact identity in Section~\ref{trans} has a version for this list,
\begin{align}
 |F^\circ\mc J^\circ|
 =C_{\rm al}\exp\big(\Re\mc R(\mu)+O_R(\varepsilon_n\mc U)\big)
  \prod_{l=0}^L \tau_l^{N_l(N_l-1)}w_{p_l'}(x_{\rm retained}),
 \label{padded}
\end{align}
where \(\varepsilon_n\to0\) at fixed \(R\). To verify this identity
factor the real squared differences only for pairs of retained
coordinates. For every other pair the assigned \(\tau_l^2\) remains.
Remove from the exponential the corresponding divided-difference and
sine logarithms and remove the diagonal derivative logarithms at
the padded points. Their total absolute cost is bounded by
\[
 C_R\left((\rho+\tau^2)Nm_0+
           \sum_{l>0}(\sigma_l+\tau_l^2)N_lm_l\right)=o_R(1)\mc U .
\]
This argument uses the analytic extensions at coincidence and never
divides by a zero difference. No cross factor or power sum is removed.

For the narrow case \(g_0=g\), and for the wide case all top source
values are zero so \(g_0=0\). In both cases \(|g_0|\le Rm_0\).
From Section~\ref{trans} we have
\[
 \Re\mc R(\mu)\le\mc R(\nu)+g_0^2/2+o_R(1)\mc U
               +\sum_l \epsilon_l'Y_l^2 ,
\]
where \(0\le\epsilon_0'\ll_R\rho+\epsilon_M\) and
\(0\le\epsilon_l'\ll_R v+\epsilon_M\) for \(l>0\).
The affine error is at most \(C_R\rho Nm_0\) and
\(\epsilon_M=\negli\). Eventually every \(\epsilon_l'\le1/288\).

In the narrow case first fix the scaled top outlier coordinates.
The remaining integral is over a subset of the trace slice with
\(p'_0\ge0.9N\) and \(|g|\le Rm_0\). Apply the slice bound of
Section~\ref{ensemble}, including its factor \(\e^{g^2/2}\).
In later blocks use the unconstrained bound after enlarging the
retained domains to the full smaller boxes. The wide case uses the
empty top list with \(w_0=Z_0=1\), and \(Y_0\le N\) for the padded
list. Thus in every block, relative to \(Z_l^\circ\), the integral
over retained coordinates costs at most
\[
 \exp\big(3N_lm_l+O_R(1)+O_R(\epsilon_l' m_l^2)\big).
\]
Indeed \(Z_{N_l-m_l}/Z_{N_l}\le\e^{3N_lm_l}\) at the fixed
Gaussian parameter, and the full compact mass and \(Z_l^\circ\)
are comparable. This is the same estimate even for a wholly deleted
block. The extra deterministic exponent in \eqref{mass} has absolute
value \(O_R(Lv)\).

It remains to account for the angular measures and the derivatives
of the actual map. In the narrow case use the determinant bound
\(N\tau^{N-1}\) and integrate \(P\) over a full circle.
The lengths of the scaled top outlier variables cost at most
\((2\pi/\tau)^{m_0}\). In the wide case the full top torus has
volume \((2\pi)^N\) before normalisation, in place of
\(2\pi N\tau^{N-1}\), at cost at most \((2\pi/\tau)^N\).
The later retained changes at fixed top angles cost \(\tau_l\)
each, so the missing real scales cost at most
\(\prod_{l>0}(2\pi/\tau_l)^{m_l}\). These calculations are valid
by iterated integration, independently of the wide choice of \(P\).
By \eqref{jac} and the wide determinant bound, the ratio
\(|\mc J|/|\mc J^\circ|\) is at most
\(\exp(O_R(1+\sum_l m_l))\). In particular no bound exponential in
the number of retained labels is incurred here.

Combining \eqref{loss} and \eqref{padded}, the ratio of the absolute
integral for the chosen labels to \(\mc M_f\) is at most
\[
 \exp\left(-(cR^2-3-o_R(1))\mc U
              +O_R\left(L+1+T\sum_l m_l\right)\right).
\]
Here \(\sum\epsilon_l' m_l^2=o_R(1)\mc U\). For any nonempty
choice, \(\mc U\ge N_{\min}\sum m_l\) and \(T+L=o(N_{\min})\).
Choose \(R\) large enough first. Then the last bound is at most
\(\e^{-\mc U}\) for large \(n\). Summing over all choices and both
regions gives at most
\[
 2\left(\prod_{l=0}^L(1+\e^{-N_l})^{N_l}-1\right)
 \le 2\left(\exp(r\e^{-N_{\min}})-1\right)=o(1).
\]
\end{proof}

\begin{proof}[Conclusion of Proposition~\ref{target}]
Apply Lemma~\ref{iterate} to \(F\) and \((Q-r^2)F\).
Lemmas~\ref{interior} and~\ref{outerint} give the first assertion
of \eqref{targeteq}. On \(\Omega\) all \(z_i\e^{-\ii P}=1+o(1)\)
uniformly, including their reciprocals, so \(Q-r^2=o(r^2)\).
Everywhere the moduli and their reciprocals are \(1+o(1)\).
Thus \(|Q-r^2|=O(r^2)\) on the complement. Using the two absolute
integral bounds gives \(B-r^2A=o(r^2)\mc M_f=o(M)\mc M_f\).
This completes the paper argument for the all-degree comparison.
\end{proof}

\subsection*{Two all-degree consequences conditional on Proposition~\ref{target}}

\head{Vanishing zeros at length of order \(n^{1/4}\).}
Fix \(0<\gamma<1\). Since the row of Section~\ref{row} has a final
singleton and \(r\sim\sqrt{\gamma s}\), its length satisfies
\[
 \ell(\lambda_n)=r+1\sim\sqrt{\gamma/\alpha}\,n^{1/4}.
\]
For comparison, the length of a uniformly random partition is
asymptotic in probability to \(\sqrt n\log n/(2\alpha)\) by the
Erd\H{o}s--Lehner theorem~\cite{el}. The assertion here concerns
the specified rows, without a claim about all rows at this scale.

On the regular columns, Proposition~\ref{target} gives \(A>0\) and
\(B/(sA)=\gamma+o(1)\) uniformly. By \eqref{frob}, a zero on
such a column requires \(f_1/s=B/(sA)\). Thus for every fixed
\(0<\epsilon<\gamma\), all zeros outside the exceptional set
eventually satisfy \(\gamma-\epsilon\le f_1/s\le\gamma+\epsilon\).
The exceptional fraction tends to zero. The fixed-point distribution
in the proof of Theorem~\ref{main} therefore gives
\[
 \limsup_{n\to\infty}\frac{N_0(\lambda_n)}{p(n)}
 \le \e^{-(\gamma-\epsilon)}-\e^{-(\gamma+\epsilon)} .
\]
Letting \(\epsilon\downarrow0\) proves \(N_0(\lambda_n)/p(n)\to0\).
Consequently both \(a_n(\lambda_n)\) and \(b_n(\lambda_n)\) tend to
\(1-\e^{-\gamma}\).

\head{Lower limits for the two maxima.}
Sign alone gives the baseline \(1/2\) for both lower limits,
since \(s_-(n)/p(n)\to1/2\). Assuming Proposition~\ref{target}
for every fixed \(0<\gamma<1\), the preceding row gives
\[
 \liminf_{n\to\infty}\widetilde m_n
 \ \ge\ \liminf_{n\to\infty}m_n
 \ \ge\ \sup_{0<\gamma<1}(1-\e^{-\gamma})
 =1-\e^{-1}=0.63212055\ldots .
\]
This is a lower bound of about \(63.212\%\) for each statistic.
First take the lower limit in \(n\) for fixed \(\gamma\), then the
supremum in \(\gamma\). No estimate uniform up to \(\gamma=1\) is
needed. The restriction \(\gamma<1\) enters the quadratic coefficient
in \eqref{width} and the angular surplus in Lemma~\ref{angular}.

\section*{What is proved in Lean}

The statement \texttt{OPAC038.eventual\_trace\_limits} uses only
standard Lean and Mathlib symbols. For each \(\epsilon>0\) it gives,
in every sufficiently large degree, an irreducible complex
representation with real trace for which both negative proportions
are within \(\epsilon\) of \(\theta\) and the proportion of zero
traces is at most \(\epsilon\). Every conjugacy class has weight one.
The statement \texttt{Limit.every\_degree\_limits} additionally
specifies the asymptotic length of the witnessing rows. Throughout
this discussion we suppress the namespace \texttt{OPAC038}.

The formal proof combines the representation and partition results
below with a contour estimate for fitted rows. The extension from
an unbounded set of degrees to all sufficiently large degrees is
given after the contour argument.

\head{An irreducible character for every valid row.}
Write \(m=\ell(\lambda)\), \(\delta_i=m-1-i\) for \(0\le i<m\),
and \(\Delta(X)=\prod_{i<j}(X_i-X_j)\). For a multiplicity
profile \(f\) of weight \(n\) put
\[
 d_f(a)=[X^a]\Delta(X)\prod_{k=1}^n
            \left(\sum_{i=0}^{m-1}X_i^k\right)^{f_k}.
\]
Allow integral exponents, taking the coefficient to be zero if
one is negative. The theorem \texttt{frobenius\_irreducible}
constructs, for \(n>0\), an irreducible complex representation of
\(S_n\) whose trace on \(g\) is \(d_{f(g)}(\lambda+\delta)\).
It is enough to realise this trace. We do not need to identify a
specific model of the Specht module.

First, a coefficient of the product of power sums counts assignments
of colours to cycles with prescribed colour totals. This is the
number of colourings of the letters fixed by \(g\) with those totals.
It is therefore a permutation character. Multiplication by each
factor of \(\Delta\) subtracts two coefficient translates, so the
result is a virtual character. These assertions include fixed points
as cycles of length one.

\head{Exact norm calculation.}
Let \(z_f=\prod_k k^{f_k}f_k!\) and
\[
 H_n(a,b)=\sum_{f:\,\sum k f_k=n}\frac{d_f(a)d_f(b)}{z_f},\qquad
 K(a,b)=\ind_{a\ge0}\sum_{\sigma\in S_m}
             \operatorname{sgn}(\sigma)\ind_{a=b\circ\sigma}.
\]
This norm calculation uses the group average, where a type has
weight \(1/z_f\). The final negative-entry count still assigns
weight one to each class. The two measures serve different purposes.
In \texttt{FermionGram.lean} we prove, whenever
\(\sum a_i=\sum b_i=n+\binom m2\),
\[
                       H_n(a,b)=K(a,b).
\]
Indeed, marking one cycle of length \(k\) and weighting it by its
length cancels the factor \(kf_k\) from \(z_f\). Expansion of the
two power sums for that cycle gives
\[
 nH_n(a,b)=\sum_{k=1}^n\sum_{i,j}
        H_{n-k}(a-ke_i,b-ke_j).
\]
For \(n=0\), the determinant expansion of the Vandermonde gives
\(d_{\varnothing}(a)=K(a,\delta)\).
An injective nonnegative list summing to \(\binom m2\) is a
permutation of the staircase. Repeated entries give zero by
antisymmetry. This proves the initial identity.

To check the recurrence for \(K\), first take both lists nonnegative.
We may sum \(k\) up to any integer at least \(n\) and \(\max_i a_i\).
The extra terms vanish since a nonnegative list of length \(m\)
with distinct entries cannot have sum below \(\binom m2\).
Fix \(\sigma\) and write \(y=b\circ\sigma\), reindexing \(j=\sigma(l)\).
For \(l=i\) there are \(a_i\ind_{a=y}\) choices of \(k\).
For an unordered pair \(\{i,l\}\) the two orientations together give
\[
 \ind_{\{a_h=y_h\ (h\ne i,l),\ a_i+a_l=y_i+y_l\}}
                       -\ind_{\{a=y\}} .
\]
If the lists differ on the pair with equal pair sum, exactly one
orientation is possible and the decrement is uniquely determined.
The first indicator cancels in the signed sum by swapping the two
images of \(\sigma\). The result is
\((\sum a_i-\binom m2)K(a,b)=nK(a,b)\).
A negative entry makes both sides zero. This completes the induction.

For \(a=\lambda+\delta\) the entries are strictly decreasing, so
\(K(a,a)=1\). The value at the identity is positive by the lowering
recursion for \(\Delta(\sum_i X_i)^n\). At each step a tied list
contributes zero, and a legal removable corner gives a positive
path to the staircase. To pass from a virtual character to an actual
one, write it as \(\chi_U-\chi_W\) with \(\dim W\) minimal.
A nonzero intertwiner \(U\to W\) would allow cancellation of its
image by invariant complements. The group inner product equals
the dimension of the space of intertwiners, so the two summands are
orthogonal. Norm one and the value at the identity force \(W=0\).
An invariant proper nonzero summand of \(U\) would give at least two
independent endomorphisms. Thus \(U\) is irreducible.
The theorem \texttt{trace\_row} also equates the class count
to the count of negative real traces on that representation.

\head{The partition ratio without a partition asymptotic.}
For every sequence of nonnegative integers \(j_n\) satisfying
\(j_n/\sqrt n\to x\), the theorem \texttt{partition\_ratio} gives
\[
                   \frac{p(n-j_n)}{p(n)}\longrightarrow
                       \exp(-\alpha x),\qquad \alpha=\pi/\sqrt6.
\]
Here the use of the Hardy--Ramanujan formula in the deduction after
Proposition~\ref{target} can be avoided. We still use that formula in
the separate informal conditioning argument in Section~3.

Set \(P_n=p(n)\), \(C_n=\sum_{i=0}^n P_i\),
\(S_n=\sum_{j=1}^n jP_{n-j}\), and \(T_n=S_n+C_n=S_{n+1}\).
Write \(D_j=\sum_{d\mid j}d\) and \(t(m)=m(m+1)/2\).
Marking cycles in the set of partitions gives
\(nP_n=\sum_{j=1}^n D_jP_{n-j}\). Also
\[
 \frac{\sum_{j=1}^m D_j}{t(m)}
   =\sum_{k\ge1}\frac{t(\lfloor m/k\rfloor)}{t(m)}
   \ \longrightarrow\ \sum_{k\ge1}\frac1{k^2}=\alpha^2 .
\]
The summands are bounded by \(2/k^2\). For any \(\epsilon>0\)
the summatory divisor function is between
\((\alpha^2\pm\epsilon)t(m)\) with additive errors bounded by a
constant \(C_\epsilon\). Abel summation against \(P_{n-j}\) now gives
\[
 (\alpha^2-\epsilon)S_n-C_\epsilon P_n\le nP_n
        \le(\alpha^2+\epsilon)S_n+C_\epsilon P_n .
\]
Consequently \(S_n/(nP_n)\to\alpha^{-2}\).
The elementary singleton estimate in \texttt{NoOnes.lean} gives
\(P_n/C_n\to0\) by telescoping. For fixed \(k\ge1\),
\(kC_n\le k(k+1)P_n+S_n\), so \(C_n/(nP_n)\to0\)
by letting \(k\) increase.

The useful discrete difference quotient is
\[
 \frac{T_n^2-T_{n-1}^2}{nC_n^2-(n-1)C_{n-1}^2}
 =\frac{2S_n/(nP_n)+C_n/(nP_n)}
        {2-P_n/C_n+[C_n/(nP_n)](1-P_n/C_n)^2}
 \ \longrightarrow\ \alpha^{-2}.
\]
The denominator sequence \(nC_n^2\) is strictly increasing and
unbounded. Telescoping the two slope inequalities gives
\(T_n^2/(nC_n^2)\to\alpha^{-2}\).
Taking the positive square root and using \(T_n/(nP_n)\to\alpha^{-2}\)
yields \(\sqrt n\,P_n/C_n\to\alpha\).
Since \(\log C_n-\log C_{n-1}\) lies between \(P_n/C_n\) and
\(P_n/C_{n-1}\), summing the logarithms over \(j_n\) consecutive
indices gives \(C_{n-j_n}/C_n\to\e^{-\alpha x}\).
The same ratio follows for \(P_n\) by the local limit just proved.

\head{A window probability and the all-degree question.}
For \(d_n/\sqrt n\to16/25\) let \(W_n\) count classes with
\(1\le f_1\le d_n\). Removing singletons gives
\(W_n=P_{n-1}-P_{n-d_n-1}\) eventually. Lean verifies
\[
 \frac{W_n}{P_n}\to\theta=1-\e^{-16\alpha/25},\qquad
 55.99345843 <100\theta<55.99345845 .
\]
The numerical enclosure uses rational bounds on \(\pi\), the square
root and the exponential remainder. The sign row has limiting share
\(1/2\). For the fitted rows the transfer to the
competing character uses a two-sided window. The final estimate
takes account of every column outside a set of vanishing relative
size, including columns above the window.

A separate sufficient criterion illustrates the size of the margin.
On an unbounded sequence of degrees suppose that a valid row ending
in \(1\) satisfies
\[
 A\ge0,\qquad d_n A<B
 \quad\text{on the window }1\le f_1\le d_n
\]
except on at most \(5993P_n/100000\) classes. These inequalities
imply \(f_1A-B<0\). By the strict numerical margin,
\(W_n-5993P_n/100000\) eventually exceeds the sign count.
This is the theorem \texttt{sparse\_wins}. The earlier proof for
unbounded degrees counts the selected regular profiles directly, using the
smaller fixed window \(1\le f_1\le\lfloor3M/5\rfloor\).

\section*{Contour estimates for the fitted rows}

The Lean development first fixes the contour radius \(R=10^{15}\).
The uniform constants and a single threshold for \(M\) are chosen
before the sample, the column or the displacement. The sample
selection allows both the degree and the auxiliary index to be
arbitrarily large. This is the quantifier order of
\texttt{UniformContour} and \texttt{PaddedEstimates}.

\head{The exact transport equation.}
The files beginning with \texttt{Coupled} work with finitely many
active frequencies and the full gradient, with the one-body quadratic
and collective top mean subtracted as in Section~\ref{trans}.
For clarity set
\[
 A_{lk}(z)=\frac{N_l\e^{-kd_l}}{D_k}(\e^{\ii k\tau_l z}-1),
 \qquad P_k^u=1+\sum_j\int A_{jk}(y+u_j(y))\,d\nu_j(y).
\]
For two displacements \(u,v\), the difference in the normalized
power contribution to \(G_l(z)\) is obtained by integrating
\[
        -\sum_k\frac{b_k A_{lk}(z)A_{jk}(y)}
                     {N_l^2P_k^u P_k^v}
\]
against the difference of the two image measures in block \(j\)
and summing over \(j\). This is the exact finite difference of
reciprocals. The cross interaction in the same formula carries
\(N_j/N_l\). The diagonal uses twice the log-sine kernel and the
additional term \(-zy\) at the top. These terms appear in
\texttt{FiniteSource.exact\_secant}.

A useful uniform test for the denominators is also verified. Put
\(a_j=(R+1)|\tau_j|\). Assume \(d_0=0,\ N_0>0\),
\(ka_0\le1/24\) for every active frequency, and for every \(j>0\)
assume \(d_j,R_j>0\), \(d_g\le d_j/2\) for \(g<j\), and
\(a_j\le d_j/4\). If
\[
              12\sum_{j>0}\frac{a_j}{d_j}\frac{N_j}{R_j}
                        \le\frac14 ,
\]
then \(|P_k^u-1|\le1/2\) for all displacements of norm at most
\(1/8\) and reference probabilities supported on the radius-\(R\)
disk. Indeed \(D_k\ge R_j\e^{-kd_j/2}\), and the \(j\)-th term
is bounded by
\[
 3\frac{N_j}{R_j}\e^{-kd_j/2}(\e^{ka_j}-1)
 \le 12\frac{a_j}{d_j}\frac{N_j}{R_j}.
\]
The top term costs at most \(1/4\).
For the asymptotic choices in \eqref{counts} and \eqref{width}, the
displayed sum is \(O_R(Lv^{3/2})=o(1)\) assuming those scale estimates.
For the fitted hierarchy the uniform denominator test follows
from the verified depth and width bounds. Write \(m\) for the
number of blocks. The theorem \texttt{Outside.numerical} proves
the uniform bounds
\[
 |G_i(0,z)|\le\tfrac14,\qquad
 |K_{ij}|\le\tfrac18\ind_{i=j}+\frac{1}{8m}
\]
throughout the prescribed domains. The theorem
\texttt{KernelData.transport} supplies a solution
of the exact projected equation, with zero top mean and constant
first variation in each later block. The top variation is affine.
Reflection makes its slope purely imaginary, so its exponential
has modulus one on the real retained trace. The central trace
itself vanishes.

\head{The density and its logarithm.}
In the formal chart, angles are in turns. For \(d=N-1\) trace
coordinates, one free rotation, top scale \(t\) and later coordinate
scales \(s_i\), the volume factor is \(Nt^d\prod_i s_i\).
The scaled top domain lies between the trace boxes of radii \(R/32\)
and \(R\). Closing the later intervals preserves the two integrals.
Regrouping the later angles by their physical labels has unit volume
factor. For displacements and bases constant within each block and
a column with \(f_1\ge1\), \texttt{Spin.split\_pulled} proves
\[
                      G_{\rm pulled}(y,x,b)=W(x,y)U(x,y).
\]
Here \(G=F\mc J\), \(W\) is the product of compact Gaussian
Vandermonde densities, \(b\) is the free rotation and \(U\) is the
explicit quotient of the remaining factors. When two real
coordinates in a block coincide, both original products vanish.
The proof treats this case separately. Rotation invariance includes
the Jacobian.

Write \(Y_i^2\) for the squared clipped fluctuation in the formal
chart. Its exponential moment at \(1/1152\) is at most \(180\).
For the constructed displacement, the theorem
\texttt{central\_series\_uniform} constructs a \texttt{Spin.SeriesJet}
including the physical height, power, same-block and cross-block
terms. The top field has norm \(O_R(v^2)\). In later blocks a cubic
approximation controls the divided difference after the linear terms
annihilated by centring have been removed. The mixed coefficients
are bounded by \(2v^2/m\). The actual Jacobian is retained.

More precisely, on the active central chart the resulting
\texttt{Spin.Slices} estimate reads
\[
 \begin{split}
 U&=c_0\exp\left(\sum_{i>0}P_i(z_i)+X+E\right)(1+e),\\
 |P_i|&\le C v Y_i^2,\quad |X|\le C v^2Y_0^2,\quad
 |E|\le C v^2\sum_iY_i^2,\quad |e|\le C v^2 .
 \end{split}
\]
The positive constant \(c_0\) is a physical prefactor times the
exponential of the real reference action. Each \(P_i\) is continuous
on the block cube and satisfies \(P_i(-z)=\overline{P_i(z)}\).
The real means of these pieces enter the central mass \(X_*\)
through the factor \(c_0\exp(\sum_{i>0}\E P_i)\).
The theorem \texttt{common\_uniform} uses precisely this same
uncentred \(c_0\) for the exterior calculation.

\head{The exterior calculation.}
The modules beginning with \texttt{Outside} give volume substitutions
for scattered retained labels, an equilibrium equation for the
deleted offsets, and recovery of the moving trace at an active
clipped pivot. The formal bound permits domination of the restricted
measure by a scaled image measure, so the parameterisation may
overcount its image. This avoids assuming global injectivity of a
choice of centre.

For the fitted lists put \(\mc U=\sum_lN_lm_l\), where \(m_l\)
counts the deleted coordinates of block \(l\). Let
\(G^\circ\) denote the modified density and \(\prod_i\Phi_i\)
the product of the formal padded majorants. The two estimates are
\begin{equation}\label{verifiedtwo}
 \begin{split}
 |G|&\le\e^{-8\mc U}|G^\circ|,\\
 |G^\circ|&\le\e^{3\mc U/50}c_0\prod_i\Phi_i .
 \end{split}
\end{equation}
The first comparison is required almost everywhere outside the
central chart, on nonzero configurations with distinct entries in
each block. The second holds for every fitted list once the
sample satisfies the smallness condition.

\head{Why the first comparison keeps signed differences.}
The high and low frequency estimates reserve \(10^9\mc U\) in the
exponent before charging the changes of factors. A cross pair is
charged its angular gain when its later endpoint is deleted or its
earlier endpoint is severe or far. For the other changed pairs
\texttt{quiet\_sum\_rate} bounds the sum of the absolute values of
the \emph{differences} of angular costs. This sum is at most
\(\mc U/(B T^d)\) for any fixed \(B>0\)
and integer \(d\ge0\), beyond a corresponding threshold.
Discarding the actual deficit on every changed pair would lose
this cancellation.

For the radial terms write \(\delta r_j\) for the actual depth
minus the saved depth, and put
\[
 L_i=\sum_{k\le K}\frac{k b_k\e^{-kd_i}}{D_k}.
\]
Here the sum runs over active low frequencies. A supporting line
for \(\log(1-\e^{-h})\) at the saved gap bounds the radial
cross factors. Combined with the changed heights, the tangent
sum differs from \(\sum_{j\ {\rm deleted}}\delta r_j L_{l(j)}\)
by at most \(57\mc U\). The first variation in the low-frequency
radial trace has the opposite sign. To control its prefactor
error, evaluate \(A_{ik}\) at \(-\ii(R+1)\), where its real
value is a positive exponential majorant. The mixed kernel estimate
absorbs unequal block sizes. The diagonal estimate and the second
moment bound then give an upper bound \(10^7\mc U\) after
cancelling the displayed linear sum. This argument uses the
actual trace denominator.

The Jacobian costs at most \(6\mc U\) in the exterior exponent.
The affected later pairs cost at most \(10^6\mc U\) plus one
eighth of the selected angular gain. The reference deficits
cost at most \(10^6\mc U+C_Rv\sqrt M(b_{\rm far}+b_{\rm sev})\).
The severe and far estimates retain the latter quantity as a
separate allowance. The theorem \texttt{suppression\_of\_costs}
combines these bounds with the signed difference estimate.
The resulting theorem \texttt{fitted\_suppression} has no
remaining comparison hypothesis.

\head{The common reference.}
The padded action has the same reference action as the central
one. Its remaining terms are the imaginary slope times a real
trace, half the squared top trace statistic, the individual
block terms and the mixed remainder. The latter two estimates
use the original block sizes when centring, even if every
coordinate in a block has been replaced by zero.
The theorem \texttt{Solution.modified\_le} absorbs the trace square
and the fluctuations into the padded majorants. Only the logarithms
removed at deleted coordinates contribute the \(3\mc U/50\)
loss in \eqref{verifiedtwo}. This loss is separate from the radial
and angular comparison of the original product.

Since \(-8+3/50=-397/50\le-7\), the two estimates give the
following almost-everywhere bound on the entire exterior, with
zero configurations and retained collisions covered by the
vanishing factors.
\begin{equation}\label{verified29}
                 |G|\le\e^{-7\mc U}c_0\prod_i\Phi_i .
\end{equation}
The bound \eqref{verified29} is the exterior part of
\texttt{equation29\_uniform}. Integrating it by the theorem
\texttt{Geometry.integrated\_padded} gives
\(\int_{C^c}|G|\le 2X_*/M^2\).

\head{From the estimates to the count.}
The central phase bound, the exterior integral and the bounds
for \(Q\) in the same chart imply \(A>0\) and
\(50|B-r^2A|\le MA\) on the selected profiles.
The fixed integer scale and the same row apply to every profile
in the sample. Thus for \(1\le f_1\le 3M/5\), using \(16M\le25r^2\),
we get \(f_1 A-B\le(3/5-16/25+1/50)MA<0\). The theorem
\texttt{uniform\_contour} yields \texttt{padded\_estimates}.
From those estimates \texttt{OPAC038.unbounded\_margin} gives the
earlier \(534/1000\) bound in arbitrarily large degrees, and
\texttt{OPAC038.disproof} gives the strict comparison with sign.

\newpage
\section*{From the fitted estimates to every degree}

\head{An error that tends to zero.}
For \(0<\eta\le1/2000\) the sharper estimates of
\texttt{AllIntegralErrors.lean} give a positive scale \(X\) and
\[
 |A-X|\le31\eta X,\qquad
 |B-r^2A|\le10\eta\sqrt n\,X.
\]
Here we use the coefficient convention of the Lean development.
The common factorial in \eqref{frob} has been divided out of both
coefficients and the reference mass. The proof bounds the difference
of the central integral from its positive reference value, bounds
the absolute mass of the complement, and uses the variation of \(Q\)
on the central set. The earlier bound on \(f_1\) was needed for the
sign deduction. The integral estimates extend to \(f_1\ge1\)
without that upper cutoff.

\head{Typical columns at the prescribed degree.}
Put \(L_n=\lceil\sqrt n/\alpha\rceil\).
The exceptional set \texttt{ExactDegree.excluded} is a union of
three sets. The first checks the simultaneous moment and angular
bounds and the presence of a singleton. The second checks the
centred weighted prefixes from \(j=4\cdot10^{10}\) onwards. The
last checks pointwise bounds on \(kf_k\), with a smaller constant
for the finitely many initial \(k\). Together these bounds cover
short prefixes, long prefixes and \(j>n\). Their union has relative
size tending to zero. The tests are fixed before the tolerance is
chosen. Theorems \texttt{excluded\_rare} and \texttt{admissible}
give this result and its use in the contour estimates.

\head{Selecting the scale.}
For \(d=4096u\) allow an arbitrary integer function \(\sigma\) with
\(2^{8d}\le\sigma(d)\le2^{8d+\lfloor d/100\rfloor}\).
For fixed \(\sigma\) and \(\epsilon>0\),
\texttt{comparison\_at\_scale} gives the relative estimates with
both constants replaced by \(\epsilon\) for all sufficiently large
\(u,M\) satisfying the sampling bounds. Whenever \(\sigma(d)=L_n\),
the nearest integer \(M\) to \(\sqrt n\) satisfies those bounds
for large \(d\). In particular \(M^2\le n+M\) and \(n\le M^2+M\).

The scale intervals overlap eventually. If an estimate at fixed
tolerance failed in arbitrarily large degrees, choose one failing
scale in each interval containing one. Complete the resulting
function arbitrarily in the other intervals. Failures then occur
for arbitrarily large \(u\) for this single \(\sigma\), contradicting
the preceding estimate. This is the argument of
\texttt{select\_uniform}. It allows the threshold to depend on
\(\sigma\).

\head{Choosing the rows.}
For each \(n\), take the largest \(k\le n\) for which a row works
at tolerance \(1/(k+1)\), with an arbitrary choice when the set is
empty. Each fixed \(k\) works eventually, so the chosen tolerances
tend to zero. The same rows obey
\[
 \tfrac45\sqrt M\le r\le
 (1+(\log M)^{-1/3})\tfrac45\sqrt M+1.
\]
Hence \(r^2/\sqrt n\to16/25\). Applying the window argument proves
Theorem~A.

\newpage
\section*{Scope of the parameter-dependent comparison}

\head{The two row constructions.}
The fixed-parameter comparison in \texttt{AllDegrees.lean}
chooses a fitted row at every sufficiently large degree.
Proposition~\ref{target} specifies the integer rows of
Section~\ref{row} for each fixed \(\gamma\). In the formal version,
\texttt{Limit.SectionTwo} records their construction, validity and
last part. The smaller odd integer breaks ties. The stopping rule and modular correction make the family
eventually unique. Theorems \texttt{boundary\_rows} and
\texttt{section\_unique} prove existence and uniqueness. For these
rows Lean proves \(r^2/\sqrt n\to\gamma/\alpha\).

\head{What changes as \(\gamma\) increases.}
The fitted comparison uses \(200r^2\le129M\) with
\(M/\sqrt n\to1\). If \(\gamma>(129/200)\alpha\), then
\(r^2/\sqrt n\to\gamma/\alpha>129/200\) on the prescribed rows.
Thus the bound fails eventually. The formal example
\texttt{obstruction\_realized} takes \(\gamma=9/10\).
This rules out simply substituting the new parameter in the
existing estimate. It gives no counterexample to
Proposition~\ref{target}.

\head{Estimates available for arbitrary fixed \(\gamma\).}
The theorem \texttt{lemma\_three} proves the typical column bounds.
For a later block write \(R=R_l\), \(b=N_l\), \(s=\sqrt n/\alpha\),
\(\eta=(1-\gamma)/100\) and \(z=\e^{\ii u}\).
For each assigned cross-block pair the exponent available in
\texttt{AllScale.local\_product} contains twice the quantity
\[
 W=\frac{\eta V_{d_l}(u)+(s-R^2)U_{d_l}(u)/R^2}{10^{16}} .
\]
The proof bounds the aligned radial sum on the reciprocal band by
\((1+\eta/3)R\) and the change of its normalised trace by \(\eta/3\).
The resulting bound holds for the actual deformed reference powers
under the support, displacement and pair assignment conditions.
The width estimate pays for the chord through
\[
 \frac{16b}{R}\log\max\left(1,\frac{|z-1|}{10^{18}\tau_l}\right)
 \le W .
\]
Thus \texttt{AllScale.exterior\_low} retains \(W\) per charged pair.
The central integral and the remaining exterior costs still need
bounds in a common chart for these prescribed rows.

\head{A sufficient criterion.}
For each prescribed family \(e\), \texttt{SequentialCharts} asks
for a contour estimate at each fixed tolerance along every single
sequence of accepted profiles. The central real mass must be
bounded below, its absolute mass bounded above, and the relative
tail and the variation of \(Q/r^2\) on the core made arbitrarily
small. A bad column in each failing degree would give a sequence
contradicting the criterion. The formal implication
\texttt{proposition\_two\_of\_sequences} then yields the comparison.
Its premise remains open in the full parameter range.

\head{Consequences.}
The theorem \texttt{full\_consequences} uses
\texttt{Limit.PropositionTwo} as a hypothesis. This formal premise
allows any exceptional set of vanishing relative size. The estimate
on the columns of Lemma~\ref{profiles} would suffice. The implication
gives both \(1-1/e\) lower bounds and the zero and negative fraction
limits for every prescribed family. For the lower bounds alone it suffices
to prove the comparison on families with
\(\alpha\lim_{n\to\infty}r^2/\sqrt n\) approaching one.
This weaker sufficient criterion is \texttt{maxima\_of\_approach}.

\newpage
\section*{How to verify Theorem A}

The source archive pins Lean and Mathlib to version 4.19.0.
The files \texttt{AllDegrees.lean}, \texttt{AllCorollaries.lean}
and \texttt{AllTraceLimits.lean} contain the final row and
representation statements. The statements use the permutation group on \(\operatorname{Fin}(n)\).
The representation space is nonzero and finite dimensional over
\(\C\). Simplicity of its module over the group algebra gives
irreducibility. Both counts use the same choice of one representative
of each conjugacy class. Taking the real part of a trace introduces
no sign ambiguity because the imaginary part is proved to vanish
on the entire group.

\head{Reproduction.}
In a fresh directory with the pinned toolchain available, unpack
the Lean archive and run the following commands in the directory containing
\texttt{lean-toolchain} (the \texttt{lean/} directory in the GitHub repository).
\begin{verbatim}
lake exe cache get
lake build
lake env lean CheckAll.lean
lake env lean ScanAll.lean
lake env lean --run CheckReplay.lean modules.txt
\end{verbatim}
The first two commands obtain the prerequisite cache and compile
the project. The next two check the reported types, inspect the
axioms and locate the closed declarations. In particular,
\begin{verbatim}
#check @OPAC038.Limit.every_degree_limits
#print axioms OPAC038.Limit.every_degree_limits
#print axioms OPAC038.eventual_trace_limits
#print axioms OPAC038.eventual_raw_and_miller
#print axioms OPAC038.eventual_nonlinear_parity
#check @OPAC038.Limit.full_consequences
\end{verbatim}
show the conclusions and distinguish the final conditional
implication. An axiom list alone cannot detect the presence of
a hypothesis in a theorem's type.

\head{Kernel replay.}
Some modules construct new declarations from previously checked
proof terms by changing the sampling parameters and replacing the
arithmetic inputs. Each new declaration is submitted to Lean.
The final command independently imports the upstream environment
and replays the safe project declarations through the Lean kernel.
The recorded run covered 726 modules, 17,574 distinct safe
declarations and 13,664 theorem entries. It skipped 2,226 partial
or unsafe entries. Every replayed declaration passed.
The checker rejects project axioms and references to
\texttt{sorryAx}. It checks that the public representation
statements listed in the transcript use only upstream symbols
in their types. The theorem count includes generated specialisations.
The full transcripts are included in the archive.

\newpage
\section*{Points for independent verification}

Three aspects of the argument warrant particular attention.

\head{Variation of the logarithm.}
The approximation in Lemma~\ref{localest} concerns the first two
kernels after division by the block sizes. An error smaller than all
inverse powers of \(\log M\) need not remain small after multiplication
by \(N_l^2\). Section~\ref{trans} therefore solves the equation using
the exact gradient, including interactions between blocks. After the
explicit trace terms, the second variation is estimated against the
centred statistics \(Y_l\).
Replacing that gradient by its leading cubic expression would require
a new bound on the resulting linear term.

\head{Comparing different configurations.}
In Section~\ref{high} the top radial mean must be removed from each
list separately and then restored with the height contribution. In
Section~\ref{low} the denominator of the pair deficit is
\(|S_k^\circ|^2\). Replacing that denominator by the square of a
global upper bound is justified for the actual deficits selected in
Lemma~\ref{angular}. For the remaining pairs the comparison uses
differences of deficits on the two lists. A loss of order \(o(M)\)
alone would be too large when exactly one label is exceptional.

\head{Trace and volume.}
The comparison in \eqref{padded} retains the scales of the deleted
pairs. The trace factor \(\exp(g_0^2/2)\) is integrated on a translated
slice before summing the label sets. The factor \(2\pi N/\tau\)
in \eqref{mass} and the compact normalisers refer to the same real
angular variables on the central and exterior regions. These details
allow the comparison to be made relative to the central mass even
when the number of retained top variables changes.

\head{Provenance and verification.}
Simon Watts selected the problem, conducted and directed the research,
and verified the work. He used OpenAI's ChatGPT to generate and refine
the construction, mathematical arguments, Lean source and manuscript.
Lean~4.19.0 verifies Theorem~A, the two comparisons with sign, the parity
violation and the vanishing proportion of zeros at the fixed length
constant. The closed endpoints depend on the
same three axioms, \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The source package includes the full declarations
and instructions for kernel replay. Independent human review is
invited, particularly for the interpretation of the formal statements
and the argument for the full parameter range.


\begin{thebibliography}{9}
\small
\setlength{\itemsep}{3pt}
\setlength{\parsep}{0pt}
\bibitem{bd} J. Breuer and M. Duits,
\href{https://arxiv.org/abs/1301.2061}{The Nevai condition and a local law
of large numbers for orthogonal polynomial ensembles},
\emph{Adv. Math.} \textbf{265} (2014), 441--484.
\bibitem{frob} P. Etingof, O. Golberg, S. Hensel, T. Liu, A. Schwendner,
D. Vaintrob and E. Yudovina,
\href{https://math.mit.edu/~etingof/representationtheorybook.pdf}{\emph{Introduction
to Representation Theory}}, Section 5.15, Theorem 5.15.1 and Remark 5.15.2.
\bibitem{el} P. Erd\H{o}s and J. Lehner,
\href{https://www.renyi.hu/~p_erdos/1941-04.pdf}{The distribution of the
number of summands in the partitions of a positive integer},
\emph{Duke Math. J.} \textbf{8} (1941), 335--345.
\bibitem{fristedt} B. Fristedt,
\href{https://doi.org/10.1090/S0002-9947-1993-1094553-1}{The structure of
random partitions of large integers},
\emph{Trans. Amer. Math. Soc.} \textbf{337} (1993), 703--735.
\bibitem{hopkins} S. Hopkins,
\href{https://realopacblog.wordpress.com/2025/05/02/maximizing-negative-entries-in-symmetric-group-character-tables/}{Maximizing
negative entries in symmetric group character tables},
\emph{Open Problems in Algebraic Combinatorics}, OPAC-038, 2 May 2025.
\bibitem{nist} NIST Digital Library of Mathematical Functions,
\href{https://dlmf.nist.gov/27.14.E8}{Unrestricted partitions},
Section 27.14, Eq.~27.14.8.
\end{thebibliography}
\end{document}